\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{main}{Theorem}

\newtheorem{mcor}[main]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}\newtheorem{remark}[lemma]{Remark}\newtheorem{example}[lemma]{Example}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Sp}{\operatorname{Sp}}

\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\GL}{\operatorname{GL}}
\tikzset{nd/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=35mm,minimum height=11mm,font=\footnotesize},mainnode/.style={nd,thick,fill=gray!10},ext/.style={nd,dashed,draw=citeblue},arr/.style={-{Stealth[length=4pt]}}}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Reciprocal trace fields and differential independence of Euler products}}
\begin{document}
\title[Trace fields and Euler products]{Reciprocal trace fields and differential independence of Euler products}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\begin{abstract}
We study sums of normalised squared traces formed by selecting
reciprocal pairs in Weil polynomials. Outside a bounded range,
one such sum generates all the individual trace fields for
noncentral subset sizes when the Galois groups contain the alternating group. A local
diameter estimate further separates the sum, in absolute Weil
height, from every algebraic number of small degree over the
maximal solvable extension. For the rank-ten application the
lower bound is linear in the prime cutoff, even for variable
positive powers. We give a sharp separate bound before translation,
an exact finite degree calculation and an extension of an
algebraic monodromy check to all coefficient primes below $4\cdot10^{10}$.
A separate moment bound gives a positive proportion of witnesses
uniformly over prescribed dense samples outside a thin set.
We also prove a polynomial comparison criterion for adjoint
traces on sets of positive upper density. Its application
across primes explicitly assumes a companion rule. Under that
rule a one-prime multiplicity bound reduces integral Tate
surjectivity over all finite extensions, in a fixed degree modulo
torsion, to finitely many subgroup tests. Given cycle ranks in
bounded lengths, comparison of a single fourth-power multiplicity
suffices for a uniform block theorem on all powers up to
exponential denominators. A separate one-place criterion applies
in the toral case. Under either of two stated comparison inputs
we obtain simultaneous specialization for binary factorization
varieties and a criterion modulo five in dimension three.
For degree $g\ge5$, infinitely many distinct large-image fields
give differential independence of the first $\binom g2-1$
ordinary moment series, including nine series in degree five.
For Euler products we compute the exact transcendence degree
of derivatives through each order from local multiplicities.
For twisted abelian varieties with individually connected
monodromy the minimum rank over positive-density prime sets
is the geometric isogeny rank. In the symplectic case we find
independence for arbitrary local choices of blocks, showing a
limitation of this test for existence of a global summand.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and statements}
The field generated by many algebraic numbers can be large while
their sum is rational. We study this issue for one natural trace.
For a symplectic similitude $F$ on $V$ of multiplier $\mu$ one has
\[
 \operatorname{Tr}(\operatorname{End}(V)(F^m))
 =\operatorname{Tr}(F^m)\operatorname{Tr}(F^{-m})
 =\operatorname{Tr}(F^m)^2/\mu^m .
\]
Here the first action is conjugation. We allow the chosen block to
vary with the prime and require no existence of a block representation
in the local theorem. A common field for \emph{every} selected trace must also contain their sum. The issue
here is what one can recover after summation and even after
subtracting an algebraic number chosen in response to the sum.

\subsection{Comparison with individual trace fields}
The descent criterion in \cite[Theorems A and B]{array25} takes
a countable collection of joint spectra as input and controls a
whole array of coefficients. In the reciprocal family,
\cite[Corollaries 11.2 and 11.3]{F} already gives the individual
degree ten for generic primes, including the normalised squared
traces over the maximal solvable extension, and independence along
a suitable subsequence. The finite degree $10^{156}$ for a field
generated by a list of traces is also known \cite[Theorem H]{F}.
Here the input is the \emph{sum}, even if the splitting fields
repeat. We recover its individual terms at qualifying primes and
control the loss under translation for each prescribed sample.
The proof does not require a single field of coefficients for
a putative constituent. In contrast, the ramification argument
in \cite[Theorems A and B, Corollary 13.1]{ramification} uses that
field property to propagate irreducibility. Its geometric
application invokes an external reciprocity theorem.

\subsection{Trace data and main bounds}

Fix $g\ge5$, a positive integer $w$ and, at each prime $p$ considered,
a monic integral $R_p$ of degree $g$. Assume
$P_p(X)=X^g R_p(X+p^w/X)$ has all complex roots of absolute value
$p^{w/2}$. Write the pairs as $(\alpha_i,p^w/\alpha_i)$, with
multiplicities. For any integer $m=m_p\ge1$ write
\[
 b_i=\alpha_i^m+(p^w/\alpha_i)^m,\qquad
 z_{p,I}=p^{-wm}\Big(\sum_{i\in I}b_i\Big)^2 .
\]
Choose $I=I_p$ with $2\le k=k_p=|I|\le g-2$ and $2k\ne g$ and put
$z_p=z_{p,I_p}$. All algebraic numbers are in a fixed algebraic
closure of $\QQ$. Call $p$ large-image if the action on the $g$
distinct roots of $R_p$ contains $A_g$, and write $M_p$ for
the splitting field of $R_p$.

Let $K=\QQ^{\rm sol}$ be the maximal solvable extension. For a finite
set $S$ of primes carrying the data above define $Z_S=\sum_{p\in S}z_p$.
Denote by $h$ the absolute logarithmic Weil height, computed by
averaging $\log\max(1,|\cdot|_v)$ over all embeddings into the
algebraic closure of each completion of $\QQ$ and summing over $v$.
Take $|p|_p=p^{-1}$ and the usual complex modulus.
Put
\[
 C_g=4^{g-1}g^g,\qquad c_g=\min\left(\frac1g,\frac{g-4}{2(g-2)}\right),
 \quad B_g=\frac{\log C_g}{(g-1)(g-2)}.
\]
\begin{main}[Recovery and separation]\label{A}
If $p\in S$ is large-image, $p>2g$ and
$c_g\log p>B_g$, then
\[
 \QQ(Z_S)\supseteq\QQ(z_p),\qquad [\QQ(z_p):\QQ]=\binom g{k_p}.
\]
This works simultaneously at all such $p$. If all terms qualify,
$\QQ(Z_S)$ is their compositum, even for repeated splitting fields.

For any algebraic $\beta$ put $D=[K(\beta):K]$. Remove at most
$\lfloor\log D/\log g\rfloor$ distinct splitting fields from
consideration, discarding every index with such a field. For a
suitable choice of the removed fields, the remaining large-image
primes $p>2g$ in $S$ satisfy
\[
 h(Z_S-\beta)\ \ge\
 \sum_{p\ {\rm remaining}}\frac{(c_g\log p-B_g)_+}{\binom g{k_p}},
 \qquad x_+=\max(0,x).
\]
Every strictly positive numerator may moreover be increased to
at least $\log p$. The same conclusions hold with $c_g$ replaced by
$\max(c_g,(g-4)m_p/(2g(g-2)))$.
\end{main}
See Sections~\ref{local} and \ref{recovery}. At $g=5$ the first
test applies from $p\ge895$ since $C_5=800000$.

\begin{main}[An untranslated bound]\label{B}
For $g=5,w=3$ one has
\[
 h(Z_S)\ \ge\ \frac15
   \sum_{\substack{p\in S,\ p>5\\p\ {\rm large\text{-}image}}}
                  m_p\log p .
\]
The constant is best possible for the local finite-place contribution.
\end{main}
See Section~\ref{height}. We give a finite example attaining the
local bound. No sharpness for the geometric family is claimed.

\begin{mcor}[The rank-ten obstruction]\label{C}
Use the reciprocal double octic and the structural and residual
inputs of \cite{F} specified in Section~\ref{app}. Suppose a
proper nonzero summand $V$ exists at a coefficient prime $\ell$.
For any $S$ of at least $\delta\pi(X)$ good primes $p\ne\ell$ up to
$X$, where $\pi(X)$ counts primes and $\delta>0$ is fixed, form
$Z_S$ using traces of the endomorphism representations of the
summands, allowing either summand and any $m_p$ at each $p$.
Set $U(X)=(\log X)^{1/100}/(\log\log X)^{51/50}$. Then
\[
 \log[K(Z_S):K]\gg_\delta U(X),\qquad
 h(Z_S)\ge(\delta/5-o(1))X .
\]
For every sequence of algebraic $\beta=\beta_X$ with
$\log[K(\beta):K]=o(U(X))$ one has
\[
                 h(Z_S-\beta)\ge(\delta/10-o(1))X .
\]
\end{mcor}
The proof is in Section~\ref{app}. In particular $\beta$ may be any
element of a solvable extension, with no height restriction. We do
not know a conflicting upper bound on the putative summand.

\subsection{Adjoint comparison}
Section~\ref{sec:adjointcomparison} gives a different way of
recognising a full simple adjoint group. At a single coefficient
prime, Theorem~\ref{thm:adjpoly} needs just a polynomial relation
of traces on a positive upper density set, with nonvanishing slices.
At different primes the argument in Theorem~\ref{thm:adjtransport}
requires a companion rule. We specify the precise use of
the December 2026 arithmetic tensor curve preprints there.

Theorem~\ref{thm:visible} extends the argument to products of
simple ideals, with a component condition for each orbit.
Theorem~\ref{thm:fourthblocks} uses one potential multiplicity
on the fourth power and short cycle ranks. It supplies the same
exceptional set of coefficient primes for every extension and
power. Corollary~\ref{cor:oneplace} gives an alternative
sufficient criterion in the toral setting. The last test in
Proposition~\ref{prop:brauertest} uses only the field of classes.

\subsection{Two differential questions}
Theorem~\ref{mom} in Section~\ref{diff} concerns ordinary generating
series with prime coefficients $z_p^j$, $1\le j\le\binom g2-1$. Its proof uses
Galois orbits at new primes. The Dirichlet series problem uses the same prime data but
a different derivation. Its answer admits arbitrarily many functions. For rational
local Euler factors consider all integral multiplicative relations
holding locally outside an allowed exceptional set. If their
lattice has corank $d$, Theorem~\ref{DirThm} gives transcendence
degree $(b+1)d$ for all derivatives through order $b$ over a field
allowing those exceptional primes. This result works without a
functional equation or analytic continuation.

For Galois representations Theorem~\ref{matrix} computes $d$ by
factoring characteristic polynomials on components. Applications
include Artin functions at arbitrary shifts and a formula for twisted
abelian varieties in Corollary~\ref{abelian}. Theorem~\ref{selection}
returns to the original splitting problem. It explains why even
unlimited tensor powers and derivatives can fail to distinguish a
global block from freely chosen local pairs.
Theorem~\ref{manythm} in Section~\ref{many} controls the abundance
of witnesses in many prescribed samples at once.

\section{Proof strategy and dependencies}
For Section~\ref{sec:fourthtest} the dashed boxes include
the two hypotheses of Theorem~\ref{thm:fourthblocks}. The
inequality compares multiplicities at all primes. The short
cycle tests also include the specified fourth power.

\begin{center}
\begin{tikzpicture}[node distance=4mm and 11mm,
 every node/.style={draw,rounded corners,text width=52mm,align=center,
 font=\small,minimum height=10mm,inner sep=3pt},
 major/.style={thick,fill=gray!10},ext/.style={dashed,draw=citeblue},
 arr/.style={-{Stealth[length=1.7mm]}}]
\node[ext] (d1) {Weight purity and cycle ranks\\in bounded length};
\node[ext,right=of d1] (d2) {Fourth-power inequality\\and Ercan, Prop.~2.2};
\node[below=of d1,major] (d3) {Connected stabilizer\\in Theorem~\ref{thm:fourthblocks}};
\node[below=of d2,major] (d4) {Blocks on all powers\\Theorem~\ref{thm:fourthblocks}};
\draw[arr](d1)--(d3);\draw[arr](d2)--(d4);
\draw[arr](d3)--(d4);\draw[arr](d2.south west)--(d3.north east);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[nd] (l) at (0,0) {Local separation\\Lemma~\ref{diam}};
\node[nd] (a) at (4.5,0) {Simple factors\\Lemma~\ref{fields}};
\node[nd] (b) at (9,0) {Slope count\\Section~\ref{height}};
\node[mainnode] (t) at (2.25,-1.6) {Theorem~\ref{A}\\Recovery and height};
\node[mainnode] (u) at (9,-1.6) {Theorem~\ref{B}\\Local constant};
\node[nd] (m) at (0,-3.2) {Uniform sieve\\Lemma~\ref{alt}};
\node[mainnode] (r) at (5.6,-3.2) {Corollary~\ref{C}\\Rank ten};
\node[ext] (f) at (5.6,-4.8) {Geometric inputs\\\cite{F}};
\node[nd] (v) at (0,-4.8) {Exact finite degree\\Proposition~\ref{finite}};
\node[nd] (i) at (10,-4.8) {Finite interval\\Proposition~\ref{prop:range}};
\draw[arr](l)--(t);\draw[arr](a)--(t);\draw[arr](b)--(u);
\draw[arr](m)--(r);\draw[arr](t)--(r);\draw[arr](u)--(r);
\draw[arr](f)--(r);\draw[arr](f)--(v);\draw[arr](f)--(i);
\end{tikzpicture}
\end{center}
Dashed boxes denote external inputs and heavy borders the main results.
The separation comes from different prime denominators, but it
also requires a quantitative estimate within a single orbit.
The key point is that unusually small variation would force
$g-1$ points into one small nonarchimedean disc.

\begin{center}
\begin{tikzpicture}
\node[nd] (o) at (0,0) {New field orbits\\Lemma~\ref{jets}, Theorem~\ref{A}};
\node[mainnode] (d) at (0,-1.6) {Ordinary series\\Theorem~\ref{mom}};
\node[nd] (p) at (4.6,0) {Prime powers\\Local multiplicities};
\node[mainnode] (e) at (4.6,-1.6) {Dirichlet jets\\Theorem~\ref{DirThm}};
\node[ext] (r) at (9.2,-1.6) {Algebraic\\Chebotarev};
\node[mainnode] (f) at (4.6,-3.2) {Components\\Theorem~\ref{matrix}};
\node[mainnode] (g) at (9.2,-3.2) {Local selections\\Theorem~\ref{selection}};
\draw[arr](o)--(d);\draw[arr](p)--(e);\draw[arr](e)--(f);
\draw[arr](e)--(g);\draw[arr](r)--(f);\draw[arr](r)--(g);
\end{tikzpicture}
\end{center}
The two differential arguments use different variables and can
be read independently. Sections~\ref{dir} and~\ref{frob} require
none of the numerical or rank-ten inputs.

\section{A local diameter estimate}\label{local}
Fix a large-image prime $p$ and extend $v_p$ to the algebraic
closure with $v_p(p)=1$ and $v_p(0)=+\infty$. Each $b_i$ belongs
to $M_p$ by the recurrence with initial values $2,\alpha_i+p^w/\alpha_i$
and coefficients $\alpha_i+p^w/\alpha_i,-p^w$. They are algebraic
integers. For any $m$ they are distinct, since otherwise double transitivity
would make all $b_i$ equal to a rational number $b$. The splitting
field of $X^{2m}-bX^m+p^{wm}$ is solvable by adjoining roots of
unity, a quadratic radical and $m$th roots. It would contain $M_p$,
which is impossible.

Let $v$ be the least valuation of any root of $P_p$.
One has $v<w/2$. Indeed equality forces all valuations to be $w/2$
by pairing. Each $\alpha_i^2/p^w$ would then be an algebraic unit
at all finite places with conjugates of modulus one. Its positive
powers would lie in a finite set by bounding the coefficients of
their monic integral minimal polynomials. All would therefore be
roots of unity, contradicting distinctness of the $b_i$ at a common
even power. The least valuation among the roots of $R_p$ is $v$,
and the least among $b_i$ is $h_0=mv$, since unequal valuations
in a pair cannot cancel. If $s$ roots of $R_p$ have valuation $v$,
the elementary symmetric function of order $s$ has valuation $sv$
by its unique smallest term. Consequently
\[
          D_0=wm-2h_0=m(w-2v)\ge m/s\ge m/g.
\]

\begin{lemma}\label{diam}
For $p>2g$ let $r=\max(0,\max_{I\ne J} -v_p(z_{p,I}-z_{p,J}))$
with both subsets of the chosen size $k$. Then
\[
 r\log p\ge
 \max\left(c_g,\frac{(g-4)m}{2g(g-2)}\right)\log p-B_g.
\]
\end{lemma}
\begin{proof}
The assertion follows from $D_0\ge m/g$ if $r\ge D_0$.
Suppose $r<D_0$. Divide all $b_i$ by one of valuation $h_0$ to
obtain $u_i$ in the local valuation ring. Modulo the ideal of
elements of valuation at least $a=D_0-r>0$, all $k$-subset
sums of the $u_i$ have the same square. At least one sum is a
unit. Otherwise comparing subsets differing by one index shows
all $u_i$ equal in the residue field, and then they all vanish
because $p>k$. Thus every sum is a unit. Any two are equal or
opposite modulo the ideal, as one of their sum and difference
is a unit.

If two entries $u_i,u_j$ differ modulo the ideal, then for
each $(k-1)$-subset $H$ of the remaining indices one has
\[
                 u_i+u_j+2\sum_{h\in H}u_h\equiv0 .
\]
Since $1\le k-1\le g-3$, comparing such $H$ shows that all
remaining entries are equal. At least one of $u_i,u_j$ differs
from their common value. Use this index and a remaining one as
the new pair in the same argument. It follows that at least $g-1$
entries have a common value $u$ modulo the ideal. This is also
true if no two entries differ. The common value is a unit since
there is a $k$-subset avoiding any exceptional entry. That entry
is either $u$ or $(1-2k)u$ by comparing sums with $k u$.
The total sum is therefore congruent to $gu$ or $(g-2k)u$,
a unit in either case. Since $\sum b_i$ is rational integral, its
valuation $h_0$ is an integer. In particular $D_0\ge1$.

Let $\Delta$ be the discriminant of the monic polynomial on the
$b_i$. It is a nonzero integer. Each difference has valuation
at least $h_0$, and differences within the cluster of $g-1$
entries have valuation at least $h_0+a$. Thus
\[
 g(g-1)h_0+(g-1)(g-2)a\le v_p(\Delta).
\]
For the opposite bound take the Vandermonde determinant on
$b_i/p^{wm/2}\in[-2,2]$. Replace its power columns of positive
degrees $j$ by the monic polynomials $2\cos(j\arccos(x/2))$,
which are monic by their recurrence. The first column
has norm $\sqrt g$, and the others at most $2\sqrt g$. Hadamard's
inequality gives $|\Delta|\le C_g p^{wm\binom g2}$. Combining,
\[
       r\log p\ge\frac{g-4}{2(g-2)}D_0\log p-B_g .
\]
Use both $D_0\ge1$ and $D_0\ge m/g$ to conclude.
\end{proof}

\section{Proof of Theorem A}\label{recovery}
\subsection{Separating individual terms}
For $p$ as in the recovery assertion, declare two $k$-subsets
equivalent when the corresponding $z$-values differ by an
algebraic integer. This is an $A_g$-invariant equivalence relation.
It is not universal by Lemma~\ref{diam}. We give the primitivity
argument for clarity. By taking complements in the permutation
action we may suppose $k<g/2$. Equivalence of two different
subsets at distance $j$ (intersection size $k-j$) would give
equivalence of all pairs at that distance. Indeed a permutation
carrying one ordered pair to another can have its parity corrected
inside one of the four membership classes of size at least two,
since $g\ge5$. Two adjacent subsets have a common neighbour at
distance $j$ from both by using $k-j$ letters of their intersection
and $j$ from outside their union, possible since $g-k-1\ge k$.
All adjacent subsets would be equivalent and successive replacements
connect all subsets. Thus the equivalence classes are singletons.
In particular all $\binom gk$ values are distinct and conjugate.

Any automorphism fixing $Z_S$ gives
\[
       \sigma z_p-z_p=-\sum_{q\in S\setminus\{p\}}(\sigma z_q-z_q).
\]
The right side is integral above $p$, and the left side is integral
at all other finite places. Equivalence forces $\sigma z_p=z_p$.
Galois correspondence proves the field assertion.

\begin{lemma}\label{fields}
For $r$ distinct large-image splitting fields the joint image over
$K$ is $A_g^r$. Among the distinct such fields represented in
$S$, at most $\lfloor\log D/\log g\rfloor$ have image smaller
than $A_g$ over $K(\beta)$.
\end{lemma}
\begin{proof}
The groups over $\QQ$ are $S_g$ or $A_g$. By simplicity of $A_g$
and triviality of its centraliser in $S_g$, two distinct fields
can share only a trivial or quadratic quotient. Hence the
commutator of the joint group projects onto every pair of simple
factors and is contained in their product. This forces equality.
Indeed, induct on the number of factors. The kernel of projection
to the first $r-1$ factors is normal in the last factor. If it were
trivial for $r\ge3$, a surjection from the previous product to
the last factor would result. Its commuting normal factor images
would make it an isomorphism on a single factor, contrary to pair
surjectivity. The product is perfect, and the quotient by it
abelian, giving the first assertion over $K$.

Passing to $K(\beta)$ reduces the joint image by index at most $D$.
Every proper subgroup of $A_g$ has index at least $g$: the coset
action is faithful by simplicity and $|A_g|>(g-1)!$.
A subgroup is contained in the product of its projections, so
$r'$ deficient projections force $g^{r'}\le D$.
\end{proof}

\subsection{The height after translation}
Remove the fields of the second assertion of Lemma~\ref{fields}.
At a remaining prime $p$, average over the embeddings of a finite
Galois extension of $\QQ$ containing $\beta$ and all the $M_q$.
Partition these embeddings into orbits under precomposition by
the image of the absolute Galois group fixing $K(\beta)$.
Within each orbit $\beta$ has constant value, the term at $p$
takes all the $\binom gk$ indexed values equally often, and the other
terms are integral at $p$. The diameter parameter $r$ is unchanged
under the initial embedding since all subsets are used.
If $r>0$, we claim that the average local contribution is at
least $\max(1,r)\log p/n$, where $n=\binom gk$. The other terms
are integral at $p$, so it suffices to count differences from an
arbitrary fixed local number $b$ in place of $\beta$.
Let $\bar z$ be the average of the $n$ indexed values at $p$.
It is rational by permutation invariance. Since $p>2g$, $n$ is
a unit at $p$. Thus $\min_I v_p(z_{p,I}-\bar z)=-r$, first
by averaging the pairwise differences and then by the ultrametric
inequality in the other direction. Write $r=A/e$ in lowest terms.
The ramification index of the local splitting field is divisible
by $e$ and divides $g!$, so $p\nmid e$.

Choose $\rho$ with $\rho^e=p$ and put
\[
        u_I=\operatorname{red}\big(\rho^A(z_{p,I}-\bar z)\big)
\]
in the algebraic closure of the residue field. At least one $u_I$
is nonzero. Local inertia permutes the $u_I$ by multiplication
by all $e$th roots of unity. Indeed the maximal unramified extension
has value group $\mathbb Z$ and contains these roots by simple-root
lifting from the residue field. The polynomial $X^e-p$ is
Eisenstein there, so each map $\rho\mapsto\zeta\rho$ extends
to an automorphism fixing that extension. It fixes all residues.
Consequently $u_{\sigma I}=\operatorname{red}(\zeta^{-A})u_I$,
and the multipliers are all distinct.

In particular $e\le n$. Equality would give an $n$-cycle on
$k$-subsets induced by one permutation of $g$ letters. This is
impossible. Such a permutation must be transitive on letters,
as otherwise intersection size with a proper orbit would be
a nonconstant invariant of subsets. But a $g$-cycle has order
$g<n$. Hence $e<n$.

If $v_p(b-\bar z)<-r$ all $n$ values contribute at least $r\log p$.
Otherwise only indices with $u_I=\operatorname{red}(\rho^A(b-\bar z))$
can contribute less. For residue zero at least $e$ indices remain.
For a nonzero residue and $e\ge2$, at least $n-\lfloor n/e\rfloor
\ge e$ remain since $n\ge e+1$. For $e=1$ at least one remains
by the diameter definition. Thus the mean is at least
$er\log p/n$, proving the claim since $er$ is a positive integer.
Combining this with Lemma~\ref{diam} finishes Theorem~\ref{A}.
\hfill$\square$

\section{Proof of Theorem B}\label{height}
Retain the notation of Section~\ref{local}, now with $g=5$,
$w=3$ and $p>5$. Reduce $b_i$ divided by a fixed element of
valuation $mv$ to obtain a vector $x$ over the residue field
with precisely $s$ nonzero entries. A nonzero $k$-subset sum
of $x$ gives a local contribution $(3-2v)m\log p$ for that
embedding. The other terms in $Z_S$ are integral at $p$.
All ten subsets are equidistributed by transitivity.

Every nonzero vector on five letters has at least four nonzero
pair sums. Indeed for support size $s$ there are $s(5-s)$
mixed pairs and at most $\lfloor s^2/4\rfloor$ cancelling
pairs inside the support, by grouping opposite values.
Thus the number is at least
$s(5-s)+\binom s2-\lfloor s^2/4\rfloor\ge4$.
For triples apply the pair assertion to the nonzero vector
$y_i=(\sum x_j)/2-x_i$ whose pair sums are the complementary
triple sums. This transformation is invertible for $p>5$.
If $3-2v\ge1/2$, this already suffices.

Since $sv$ is an integer, the remaining possibilities are
$s=3,v=4/3$ and $s=5,v=7/5$. In the former case at least
seven pairs work. For triples there are three with just one
support letter, plus two for each nonzero pair inside the support.
If only one such pair exists, the three entries are $a,a,-a$
up to order and the whole triple also works. This gives at least
six successful subsets.

For $s=5,v=7/5$ the five roots of $R_p$ after division by
$p^{7/5}$ have residues equal to a nonzero scalar times all
fifth roots of unity. Indeed, each intermediate coefficient of
the rescaled monic polynomial has positive valuation by integrality
of the original coefficient and the strict fractional rounding
of $7j/5$ for $1\le j<5$. The constant term is a unit.
The smaller-valuation root in each reciprocal pair determines the
residue both before and after taking powers. Thus up to a common
nonzero scalar the entries of $x$ are the $m$th powers of the
fifth roots of unity. If $5\mid m$ all are one. Otherwise no
pair cancels, and no triple cancels by taking the complementary
pair in their total sum zero. All ten subsets work. In each case
the average is at least $m(\log p)/5$, as claimed.

For sharpness take $p=7$ and
\[
             R(T)=T^5-4p^3T^3+3p^6T+p^7.
\]
Its signs alternate at $-37,-25,-10,0,25,37$, all in
$(-2p^{3/2},2p^{3/2})$. Thus the reciprocal lift is Weil.
The types modulo three and five are $(2,3)$ and $(5)$.
Cubing gives a transposition, whose conjugates by the five-cycle
generate $S_5$ since the corresponding edge graph is connected.
The Newton polygon has a single segment giving $v=7/5$ on
all five roots of $R$. Every subset attains equality in the local
contribution for every $m$.
\hfill$\square$

\paragraph{Weighted sums and the local hypothesis.}
Both bounds and the field recovery hold, with unchanged constants,
for
\[
 Z_S(c)=\sum_{p\in S} c_p z_p,\qquad
 c_p\in\QQ,\quad v_q(c_p)\ge0\ (q\in S),\quad v_p(c_p)=0.
\]
Indeed, at $p$ every other summand remains integral. Multiplication
by $c_p$ preserves the valuation of each difference of two
$p$-terms. If an automorphism fixes the weighted sum then
$\sigma z_p-z_p$ is integral above $p$ by division by the unit
$c_p$, and is integral elsewhere by the original formula for $z_p$.
The field argument is therefore unchanged. In each orbit used in
the translated estimate we replace the local centre $b$ by $b/c_p$.
The slope count for the untranslated bound also stays unchanged.
The unit requirement matters for that count. On a singleton sample
the choice $c_p=p^{wm_p}$ makes the term an algebraic integer, so its
entire finite-place contribution vanishes.

\section{The geometric application}\label{app}
The ordered reference tuple in \cite[Section 1]{F} is
\[
                ((1,2),(1,-9),(1,7/9),(1/7,-1/2)).
\]
In general a reciprocal tuple $((a_i,b_i))_{i=1}^4$ has nonzero
entries with product one. In this description the letters $b_i$
are parameters, unrelated to the powered sums above.
Nondegeneracy means $a_i\ne b_i$ and $\prod_i s_i\ne1$ for every
$s_i\in\{a_i,b_i\}$. The double octic has equation
$y^2=\prod_i(x_i-a_i x_{i+1})(x_i-b_i x_{i+1})$ with cyclic indices.
Use the rank-ten minus summand of third cohomology defined
in \cite[Section 1]{F}, with geometric Frobenius multiplier $p^3$.

\subsection{The two estimates needed for the moving fields}\label{aux25}
Here $g=5$. Let $S_0$ be a fixed finite set containing all primes of bad reduction and the fixed exceptional primes for the residual representations. Write $G_q$ for the projective residual image at an auxiliary prime $q\equiv3\bmod4$ containing $\operatorname{PSp}_{10}(\FF_q)$. Such primes have positive lower density in dyadic intervals. We use the pairwise product property of the images. These hypotheses are verified independently in the proof of Corollary~\ref{C} below. For $p\notin S_0\cup\{q\}$ the multiplier is $p^3$ modulo $q$ and $P_p$ is the characteristic polynomial before projectivization. A hit means membership of the projective Frobenius class in the indicated set.

A type is a partition of $g$ into odd parts. Put $h=2g^2+g$.
We use geometric Frobenius throughout. Replacing a class by its inverse
does not change any of the estimates below.

\begin{lemma}\label{tor}
For all sufficiently large auxiliary $q$ and each type $\tau$
there is a union $E_q(\tau)$ of conjugacy classes of $G_q$,
of proportion at least $\eta_g>0$. Every member has odd order
and belongs to an abelian subgroup of size $\gg_g q^g$.
If a good prime $p\ne q$ hits the union, $R_p\bmod q$ is separable
of type $\tau$ and the $2g$ roots of $P_p$ remain distinct after
raising them to any common positive power in characteristic zero.
\end{lemma}
\begin{proof}
Put $M=2((2g)!)^2$. For each part $d$ take the symplectic space
$\FF_{q^d}\oplus\FF_{q^d}$ with alternating pairing
$\mathrm{Tr}_{\FF_{q^d}/\FF_q}(uv'-u'v)$ on $(u,v),(u',v')$.
Use multiplication by $(x,x^{-1})$, with $x$ in the subgroup
of order $(q^d-1)/2$. This order is odd since $q^d\equiv3\bmod4$.
Take the direct sum over the parts. Require distinct eigenvalues
after each of the powers $1,\ldots,M$.

For a fixed power $m$, equality within a block, after applying a
Frobenius automorphism and possibly inverting, requires
$x^{2m}=1$ or $x^{m(q^i\pm1)}=1$ with $1\le i<d$. At most
$O_g(q^{d-1})$ choices are lost. For earlier blocks already chosen,
each cross equality fixes a value of $x^m$ after applying the
inverse Frobenius automorphism. This costs $O_g(1)$ more.
Thus we retain $\gg_g q^g$ tuples. At most $(2g)^g$ tuples give
a fixed spectrum, since each $x$ is an eigenvalue.

In the symplectic group the centraliser of any retained element
has order $\prod_d(q^d-1)$, with repetitions. Indeed it preserves
all eigenlines, and the scalars on paired lines are inverse while
conjugate lines have conjugate scalars. These conditions give the
full multiplication torus. Hence the retained spectra give classes
whose total size is $\gg_g|\Sp_{2g}(\FF_q)|$. Projecting loses at
most a factor two. The projected tori have size $\gg_g q^g$.
Take the union of the $G_q$-conjugates of the images. The index
of the projective symplectic group in $G_q$ is at most two by the
multiplier modulo squares. This proves the size and order assertions.

A lift of a conjugate has the indicated spectrum up to a common
scalar, with multiplier scaled by its square. The reciprocal pairs
are distinct and have distinct sums, since their product is fixed.
Frobenius permutes the pairs in cycles of lengths $d$ by construction.
This proves the reduction assertion. An equality of two powered
roots in characteristic zero would give a root of unity of order
$b$ in a splitting field of degree at most $(2g)!$. Then
$\sqrt{b/2}\le\varphi(b)\le(2g)!$ by the prime-power formula
for Euler's function. Thus $b\le M$, contrary to distinctness
after reduction at the tested power $b$.
\end{proof}

\subsubsection*{A uniform avoidance estimate}
Put $z=\log X$, $w=\log\log X$ and
\[
 Y=c(z/w^2)^{1/(4g^2)}
\]
with a sufficiently small fixed $c>0$. Let $\mathcal Q$ be the
auxiliary primes in $[Y,2Y]$ and $u=|\mathcal Q|\asymp U(X)$,
using the prime number theorem and the lower bound in the hypotheses.

\begin{lemma}\label{sieve}
Choose a type $\tau_q$ separately at each $q\in\mathcal Q$
in the sense that the list is arbitrary and fixed before counting.
The number of good primes $p\le X$ hitting none of the $E_q(\tau_q)$
at $q\ne p$ is $O(\pi(X)/u)$ uniformly in the list.
\end{lemma}
\begin{proof}
Write $a_q=|E_q(\tau_q)|/|G_q|$. Omit $S_0\cup\mathcal Q$ initially.
Let $N_q$ count the hits and $N_{qq'}$ the joint hits for $q\ne q'$.
We show, with uniform constants,
\begin{equation}\label{counts}
 N_q=(a_q+O(z^{-2}))\pi(X),\qquad
 N_{qq'}\le(a_q a_{q'}+O(z^{-2}))\pi(X).
\end{equation}

Let $F/\QQ$ be a single or joint projective image field,
$n=[F:\QQ]$ and $D_F$ its absolute discriminant.
From $|\operatorname{PGSp}_{2g}(\FF_q)|
=q^{g^2}\prod_{i=1}^g(q^{2i}-1)<q^h$ we get $n\ll Y^h$ or
$n\ll Y^{2h}$ respectively. Also $\log D_F\ll n\log Y$.
Indeed at a ramified prime $r$ with index $e$ the local different
exponent is at most $e-1+e v_r(e)$. Over the maximal unramified
subextension use an Eisenstein polynomial for a uniformiser.
In its derivative the nonzero terms at the uniformiser have distinct
valuations modulo $e$, so the leading term bounds the minimum.
Taking norms gives $v_r(D_F)\le n(1+v_r(n))$ since $e\mid n$.
Sum over $S_0$ and at most two other primes.

For a single field $\log(D_F n^n)\ll z^{2/3}$ since
$h/(4g^2)\le 11/20$. By \cite[Theorem 1.1]{TZ}, the count in
a conjugacy class, divided by its relative size, equals
\[
 \big(\operatorname{Li}(X)-\theta\operatorname{Li}(X^\beta)\big)
 (1+O(\exp(-c_1 z^{1/6}))),
\]
where the second term is absent or $|\theta|=1$ and $\beta$ is
a real exceptional zero of $\zeta_F$. Here and below $c_i>0$
denote constants. If $1-\beta>1/(16\log D_F)$ this term is
$O(\operatorname{Li}(X)\exp(-c_2 z^{1/3}))$. Otherwise Stark's
descent theorem \cite[Lemma 10]{Stark} for the normal field $F$
gives a quadratic subfield whose zeta function vanishes at $\beta$.
Its fundamental discriminant has absolute value $f\ll_{S_0} Y$ by
the ramification set. The corresponding primitive quadratic
character $\chi$ satisfies $L(\beta,\chi)=0$ since the Riemann
zeta function has no real zero in $(0,1)$. The quadratic class
number formula gives $L(1,\chi)\gg f^{-1/2}$ (in the real case
the regulator is bounded below by a positive absolute constant).
Partial summation using $|\sum_{j\le t}\chi(j)|\le f$ gives
$|L'(\sigma,\chi)|\ll f$ on $[1/2,1]$ by integrating
$(1+\log t)t^{-3/2}$. Hence $1-\beta\gg Y^{-3/2}$, also sufficient.
Summing the relative errors over the classes and using the prime
number theorem with its classical error proves the first estimate.

For a joint field choose for each tested class a representative in
the product $H$ of the two projected tori of Lemma~\ref{tor}.
This is allowed by the joint image assumption. Put $E=F^H$,
$n_E=n/|H|\ll Y^{4g^2}$ and
\[
 \mathcal M=D_E\,n_E^{n_E}\max_{\chi\in\widehat H}
                   \mathrm N_{E/\QQ}\mathfrak f_\chi ,
\]
where $\mathfrak f_\chi$ is the finite conductor.
For a fixed local prime let $a(\chi)$ be its conductor exponent.
For any $\psi$,
$a(\psi)\le a(\chi)+a(\psi\chi)$ by restriction to the unit
filtration. Averaging in $\chi$ bounds any exponent by twice its
mean, also after summing with local logarithmic weights.
The conductor-discriminant identity
$D_F=D_E^{|H|}\prod_\chi\mathrm N_{E/\QQ}\mathfrak f_\chi$
therefore yields
\[
 \log\mathcal M\le
   (2\log D_F+n\log n)/|H|\ll Y^{4g^2}\log Y.
\]
Theorem 1.4 of \cite{TZ} applies since $z/\log\mathcal M\to\infty$.
Its two relative errors are bounded up to absolute factors by
$\exp(-c_3 z/\log\mathcal M)$ and $\exp(-c_3\sqrt{z/n_E})$.
Both are $O(z^{-3})$ on fixing $c$ small enough, since the
exponents in absolute value are at least constant multiples of
$c^{-4g^2}w$ and $c^{-2g^2}w$ respectively. Any exceptional
contribution subtracts a positive logarithmic integral, because a
real character of $H$ takes value $+1$ at our odd-order
representative. Thus an upper bound is enough. Summing the class
bounds gives the second part of \eqref{counts}. Removing the
additional $O(u+|S_0|)$ primes has negligible cost in both estimates.

For each remaining $p$ let $Z(p)=\sum_{q\in\mathcal Q}
(\mathbf{1}_{E_q(\tau_q)}(\mathrm{Frob}_p)-a_q)$, using the respective
projective images. The diagonals contribute at most $u\pi(X)$ to
$\sum_p Z(p)^2$. By \eqref{counts} each off-diagonal contributes
at most $O(z^{-2}\pi(X))$, as the two single terms occur with
negative coefficients. Thus the second moment is $O(u\pi(X))$.
On the avoiding set $|Z(p)|\ge\eta_g u$, proving the claim after
restoring the omitted primes.
\end{proof}

\subsubsection*{Permutation groups and trace fields}
Write $M_p$ for the splitting field of $R_p$. Call $p$ generic
if all positive powers preserve the distinctness of all $2g$ roots
and $\Gal(M_p/\QQ)$ contains $A_g$ acting on the $g$ pair sums.

\begin{lemma}\label{alt}
All but $O(\pi(X)/u)$ good primes up to $X$ are generic. Uniformly
for every number field $M$ in our algebraic closure,
$M_p=M$ for at most $O(\pi(X)/u)$ generic primes up to $X$.
\end{lemma}
\begin{proof}
Require a hit for each of the following types with repetitions ignored.
Use $(5)$ and $(3,1,1)$.
Lemmas~\ref{tor} and \ref{sieve} bound the exceptional set.
Separable reduction makes $M_p$ unramified at the test prime by
Hensel lifting over the unramified extension splitting the reduction.
The cycle type thus occurs in the group.

A full cycle gives transitivity. In prime degree the size of any block divides the degree, so this action is primitive.

The supports of conjugates of the 3-cycle form a connected hypergraph
since its components are blocks. Starting with one triple, suppose
we have the alternating group on a union of letters. A triple with
two old letters and one new gives all such 3-cycles by conjugation
and inversion, since the alternating group on at least three letters
is transitive on unordered pairs. These generate the enlarged
alternating group together with the old one. For a triple $(a,b,c)$
with just $a$ old, obtain $(a',b,c)$ for a different old $a'$.
Conjugating by $(a,b,c)$ gives a triple on $a',c,a$, reducing to
the previous case twice.

For a specified $M$ use type $(3,1^{g-3})$ when $q$ splits
completely in $M$, and $(1^g)$ otherwise. A hit excludes $M_p=M$
in either case, including ramification. Apply Lemma~\ref{sieve}
to this single list. The bound is independent of $M$.
\end{proof}

\subsection{Application of the estimates}
\begin{proof}[Proof of Corollary~\ref{C}]
By \cite[Theorem A]{F} a splitting consists of symplectic
similitude blocks of ranks four and six with that multiplier.
The trace on either endomorphism representation at the $m$th
power is exactly $z_p$ for two or three pairs. A fixed embedding
into an algebraic closure of the local field identifies these
quantities with algebraic numbers.

We use the following two estimates of Lemma~\ref{alt}.
All but $O(\pi(X)/U(X))$ primes up to $X$ at good reduction
have large image on the five pair sums, and among the generic
primes counted there each fixed splitting field occurs at most
$O(\pi(X)/U(X))$ times, uniformly in the field. The hypotheses
are projective residual images containing $\operatorname{PSp}_{10}$
independently in pairs at $\gg Y/\log Y$ primes $q\equiv3\bmod4$
in each large interval $[Y,2Y]$, with compatibility and ramification
outside a fixed set and $q$ as in \cite{F}. For clarity, take $q$
with $R_{13}$ irreducible modulo $q$. Its totally real $S_5$-field
is disjoint from $\QQ(\sqrt{-1})$, so adding the congruence
condition gives density $1/10$. The required residual containment
is \cite[Propositions 15.2 and 15.3]{F}. Pair independence on
the simple groups follows from their different orders, by the
two-factor kernel argument in Lemma~\ref{fields} applied to the
commutators. The remaining multiplier square classes are independent
by the cubed cyclotomic multiplier and the Chinese remainder theorem.
This verifies the inputs without any companion hypothesis on a block.

Discard the exceptional set in those estimates and $p<895$.
The remaining sample has $\gg_\delta U(X)$ distinct splitting
fields. One index from each supplies degree ten over $K$, with
independent orbits by Lemma~\ref{fields}. Theorem~\ref{A} puts
them all inside $K(Z_S)$ and proves the degree assertion.
For $\beta$ as stated, the additional discarded fields account
for $o(\pi(X))$ primes. The surviving $\log p$ sum is at least
$(\delta-o(1))X$ by deleting also $p<X/\log X$ and applying
the prime number theorem. At every surviving prime the numerator in
Theorem~\ref{A} is positive, so inertia gives at least
$(\log p)/10$. This proves the translated estimate. Apply
Theorem~\ref{B} to get the untranslated one.
\end{proof}

An incompatible upper bound on the height after translation by any
solvable number along a positive proportion would therefore suffice
to exclude a split. This is a different requirement from a height
bound on a single trace. The weights in this sum are essential:
the denominators come from the endomorphism action, and taking
unnormalised powers instead does not give this argument.

\section{One scalar on a finite sample}
Put $S_*=\{p:11\le p\le997,\ p\text{ prime}\}$ and
$T=\{19,29,31,41,61,67,331\}$. Use the reference polynomials in
\cite[Section 15, subsection on independent fields]{F}. The
splitting-field calculation there already treats seven reducible
quintics. We include their contributions to the degree over
$\QQ$ and test whether one scalar suffices for the full sample. The row at 11 has
only rational pair sums.
\begin{proposition}\label{finite}
For arbitrary choices of $m_p\ge1$ and two or three indexed pairs
at each prime in $S_*$, let $a$ count the indices of $T$ at which
the selection contains one or three pairs from the irreducible
quartic. Then
\[
 [\QQ(Z_{S_*}):\QQ]=10^{156}4^a6^{7-a},\qquad
 [K(Z_{S_*}):K]=10^{156}.
\]
The sum generates all individual $z_p$ over $\QQ$.
\end{proposition}
\begin{proof}
For $p>11$ the quintic modulo $p$ has just one unit root,
simple, with the other four roots of positive valuation. This
is checked on the rows by reducing the coefficients. At primes
in $T$ the rational root, in the displayed order of $T$, is
$76,-174,248,246,366,-536,1324$ respectively, always divisible
by $p$. For $p=11$ the polynomial is $(X-44)(X+44)^3(X+60)$.

For each remaining factor of degree five or four the group is
$S_5$ or $S_4$ respectively. We detail the finite checks so this
use of the input rows can be verified independently of the larger
signed group calculation in \cite{F}. For the quintics find
separable types $(5)$ and either $(2,3)$ or $(2,1,1,1)$.
For the quartics use $(4)$ and $(3,1)$, forcing order divisible
by twelve and an odd permutation, hence order twenty-four.
Testing successive odd primes through 157 suffices. Compute each
of the 163 discriminants by the resultant with the derivative.
Test their quadratic characters at successive primes from 1009
excluding divisors of the discriminants. The first 164 retained
columns, ending at 2377, give binary rank 163 when nonsquares
are encoded by one. Thus the discriminants are independent modulo
squares. The fields form a direct product since any nontrivial common
Galois quotient with a new factor would have a quotient of order
two by the normal subgroup lists for $S_4,S_5$. Its quadratic
field would already come from a product of earlier signs, excluded
by independence. Induction proves the product claim.

Two different conjugate selections at one prime differ within
the transitive factor. Move a letter in their difference to the
unique unit root. The corresponding powered pair sum is a unit
and all others have positive valuation by the
quadratic equation with product $p^3$ for the underlying pair.
Hence one selected square divided by $p^{3m}$ has valuation
$-3m$ and the other strictly greater valuation. Their difference
cannot be an algebraic integer. The recovery proof of
Theorem~\ref{A} now works also at these small primes.
The orbits have sizes ten, four or six as indicated. Over $K$
the quartic fields disappear by solvability while the perfect
product of the $A_5$ factors survives. This gives both formulas.
\end{proof}

\section{Differential independence of moment series}\label{diff}
There is a second way to use the variation of the fields. It
requires only infinitude of distinct large-image fields. It works
even if the unobserved coefficients between successive observations
are chosen using all preceding fields. For classical coefficient
restrictions on differential equations see \cite{LKU}. Here the
input is variation under automorphisms fixing the earlier coefficients.

Use an indeterminate $T$ and write $\partial=d/dT$. Throughout,
the jet through order $b$ consists of the derivatives of orders
zero through $b$, including the original function. A tuple of
formal power series is differentially algebraically independent
over a differential field if no nonzero polynomial over that field
in finitely many of the series and their derivatives vanishes.
Inside $\overline\QQ((T))$ take the differential field
\[
 \mathcal L=\bigcup_{K\subset E\subset\overline\QQ,\ [E:K]<\infty} E((T)).
\]
Each relation would use only one finite extension of $K$.
We first isolate the formal argument.

\begin{lemma}\label{jets}
Let $E\subset\overline\QQ$ and
$Y=(Y_1,\ldots,Y_r)=\sum_{i\ge0}v_iT^i$ with
$v_i\in\overline\QQ^r$. Suppose that for infinitely many $n$,
the orbit of $v_n$ under automorphisms fixing $E$ and all
$v_i$ for $i<n$ affinely spans $\overline\QQ^r$.
Then $Y$ is differentially algebraically independent over $E((T))$.
\end{lemma}
\begin{proof}
Use $\theta=T\partial$ in place of $\partial$, an invertible
triangular change of jet coordinates over $E((T))$. Choose a
relation $P(T,(\theta^jY_i)_{i,j})=0$ of least total degree in
the jet variables and clear all negative powers of $T$ in its
coefficients. Some partial derivative with respect to a jet
variable is a nonzero polynomial by characteristic zero.
By minimality each such nonzero polynomial stays nonzero after
evaluation. Let $e$ be the minimum order in $T$ of these
evaluated partial derivatives, and $b_{ij}$ their coefficients
at $T^e$, with zeros allowed. At least one polynomial
$B_i(X)=\sum_j b_{ij}X^j$ is nonzero.

Choose $n>e$ as in the hypothesis, large enough that the vector
$B(n)$ is nonzero. For any allowed $\sigma$, apply $\sigma$ to
the relation and subtract the original one. Since
\[
 \theta^j(\sigma Y_i-Y_i)=
 n^j(\sigma v_{n,i}-v_{n,i})T^n+O(T^{n+1}),
\]
terms of degree at least two in these increments have order
at least $2n>n+e$. The coefficient of $T^{n+e}$ gives
$B(n)\cdot(\sigma v_n-v_n)=0$ for all $\sigma$, a contradiction.
\end{proof}

\begin{main}[Moment series]\label{mom}
Use the data of Section~1 for $g\ge5$ on a set $\mathcal S$ of
primes. Suppose infinitely many distinct large-image splitting
fields occur. Put $r=\binom g2-1$. More generally, take any
$r\ge1$ such that at infinitely many first occurrences $p$
of a large-image field, $\binom{g}{k_p}\ge r+1$.
For $1\le j\le r$ let $Y_j=\sum_{n\ge0}a_{j,n}T^n$ satisfy
\[
 a_{j,p}=z_p^j\ \ (p\in\mathcal S),\qquad
 a_{j,n}\in K(M_p:p\le n,\ p\in\mathcal S)\ \ (n\ge0).
\]
Then these $r$ series are differentially algebraically independent
over $\mathcal L$, and also over $\mathbb C(T)$ for each choice
of complex embedding. In particular $r=9$ works for $g=5$.
\end{main}
\begin{proof}
Write $B_n=K(M_q:q\le n,\ q\in\mathcal S)$. Let $p$ be a first
occurrence as in the statement. First adjoin to $K$ only the
earlier large-image splitting fields, obtaining $D$. By
Lemma~\ref{fields}, $\Gal(DM_p/D)=A_g$.
Every other earlier splitting field has degree strictly less
than $|A_g|$ over $\QQ$. Indeed its group embeds in $S_g$
and does not contain $A_g$, the unique subgroup of index two
since the transpositions are conjugate and generate $S_g$.
This also covers repeated roots by using only the distinct roots.

Adjoin the other fields one at a time. If the current field is
$D'$ and the next is $D''$, then $D''/D'$ is Galois of degree
less than $|A_g|$. Provided $\Gal(D'M_p/D')=A_g$, the
intersection $D'M_p\cap D''$ is Galois over $D'$ and must
equal $D'$ by simplicity and the degree bound. Thus
$\Gal(D''M_p/D'')=A_g$ by restriction. Induction gives
$[B_p:B_{p-1}]=|A_g|$. No solvability of the other groups is
needed. The inequality $\binom g{k_p}\ge\binom g2$ follows
from $2\le k_p\le g-2$.

Fix $E$ as in the union defining $\mathcal L$.
The positive integers $[EB_n:B_n]$ are nonincreasing and eventually
constant. At sufficiently late first occurrences this gives
$[EB_p:EB_{p-1}]=|A_g|$ by the tower law. The full $A_g$ acts
while fixing all earlier coefficients. By Theorem~\ref{A} and
its orbit proof, $z_p$ has $\binom g{k_p}$ distinct values
under this action. Choosing $r+1$ of them gives vectors
$(z,z^2,\ldots,z^r)$ that affinely span by the Vandermonde
determinant. Apply Lemma~\ref{jets}. This holds for every $E$.
Finally a complex rational-function relation would, on clearing
denominators, give a finite linear dependence over $\mathbb C$
between distinct formal monomials in $T$ and the jets. All
coefficient rows of the resulting linear system are algebraic
and a finite subset spans their row space. The same dependence
exists with algebraic scalars, which belong to a finite extension
of $K$. This is impossible by the first assertion.
\end{proof}

\begin{corollary}\label{euler}
In the setting of Corollary~\ref{C}, assume a proper summand
$V$ exists. Take the incomplete Euler products of
$\operatorname{End}(V)^{\otimes j}$ for $1\le j\le9$, omitting
the bad primes and $\ell$. Their ordinary coefficient generating
series are differentially algebraically independent as above.
\end{corollary}
\begin{proof}
At each retained prime write $D_{j,p}$ for the Frobenius
endomorphism of the indicated tensor power. Define $a_{j,n}$
multiplicatively by
$\sum_{t\ge0}a_{j,p^t}X^t=\det(1-X D_{j,p})^{-1}$ at the
retained primes, and by the constant one at the omitted primes.
The ordinary series is $\sum_{n\ge1}a_{j,n}T^n$.
The prime coefficients are exactly $z_p^j$ with $m_p=1$.
Traces of all positive powers belong to $M_p$, since
$\alpha^t+(p^3/\alpha)^t$ is a polynomial in the pair sum by the
two-term recurrence. Newton identities then give the required
field containment, including for repeated roots.

For completeness, infinitude of distinct $M_p$ of large image
can be obtained without the quantitative estimate of Lemma~\ref{alt}.
Use the infinitely many large residual primes $q$ from
Section~\ref{app}. At any finite list of different such primes
the joint image contains the product of the symplectic groups.
Indeed the commutator subgroup lies in their product and projects
onto each perfect symplectic group. These groups have pairwise
different simple projective quotients and no other nontrivial
simple quotients. A proper subdirect product of two groups gives
a common nontrivial quotient by taking the kernels in each factor.
Induction applies since a simple quotient of a product comes
from a factor.

For any proposed finite list of splitting fields take one distinct
large auxiliary $q$ per field, unramified there. Require the
pair-sum polynomial modulo that $q$ to have five distinct roots
in the base field if Frobenius in the listed field is nontrivial,
and to be irreducible otherwise. Its Frobenius order will then
differ from that of the listed field. At two further auxiliary
primes prescribe cycle types $(5)$ and $(2,1,1,1)$.
All these conditions are realised in $\Sp_{10}(\FF_q)$.
Indeed use the direct sum of an invertible operator on a
five-space and its inverse transpose on the dual. For each
desired cycle length $e$ use multiplication by a generator of
$\FF_{q^e}^{\times}$ on a block of dimension $e$. Its sum with
its inverse has degree $e$ since $q^i\not\equiv\pm1\bmod(q^e-1)$
for $0<i<e$ at large $q$. For singleton blocks choose distinct
scalars up to inversion, avoiding $\pm1$.
Chebotarev now realises the simultaneous conditions at a good
prime $p$. The two extra conditions force $S_5$, since conjugating
a transposition by a five-cycle yields transpositions on a
connected graph. The other conditions exclude every listed field.
Apply Theorem~\ref{mom}.
\end{proof}
This conclusion concerns formal ordinary generating series.
It makes no assertion about differential equations in the complex
variable of a Dirichlet series. A relation for the nine series
would rule out a split. No such relation is supplied by rationality
of the characteristic polynomials of the full representation.

\section{An exact rank formula for Euler products}\label{dir}
We now use Dirichlet series in a complex variable $s$.
A derivative is always with respect to $s$ from here on.
The arithmetic-function Jacobian method has a long history.
See Shapiro and Sparer \cite{SS} and Pong \cite[Theorem 3.5]{Pong}
for independence criteria. Our aim is to compute the exact rank
at \emph{every} order from the local Euler divisors. The proof uses
the full sequence of powers of each prime, even when all first
coefficients vanish.

\subsection{Coefficients and relations}
Write $\mathcal D$ for the ring of formal complex Dirichlet
series. Its elements are arbitrary coefficient families
$\sum_{n\ge1}a_n M_n$, with
$M_n=\prod_p X_p^{v_p(n)}$ and $M_n M_k=M_{nk}$.
Each coefficient of a product involves finitely many divisors.
The least index of a nonzero coefficient is multiplicative,
so $\mathcal D$ is a domain. The derivation $\partial$ acts by
$\partial M_n=-(\log n)M_n$. Formal logarithms at constant term
one are defined coefficientwise by the usual expansion, since
the $j$th power of a series of constant term zero starts at
index at least $2^j$.

Let $\mathfrak I$ be a proper ideal of subsets of the primes,
closed under subsets and finite unions and containing all finite sets.
The prime support of a series is the union of the prime divisors
of indices with nonzero coefficient. Write $K_{\mathfrak I}$ for
the fraction field of the subring with prime support in $\mathfrak I$.
A particularly useful ideal is
\[
 \mathfrak I_P=\{S:\overline\delta(S\cap P)=0\},\qquad
 \overline\delta(S)=\limsup_{x\to\infty}
 \frac{\#\{p\in S:p\le x\}}{\pi(x)},
\]
where $\pi(x)$ counts primes and $\overline\delta(P)>0$.

For the analytic version take the same fraction field construction
with series absolutely convergent in some right half-plane, setting
$M_n=n^{-s}$. Enlarge it by adjoining all meromorphic functions
$\phi$ on $\mathbb C$ with Nevanlinna characteristic
$T(r,\phi)=o(r)$, in particular $s$ itself. Denote this compositum,
as a field of germs on right half-planes, by $B_{\mathfrak I}$.
Only algebraic operations on this coefficient field will be needed.

For $1\le i\le r$ let
\[
 F_i=\prod_p\prod_{\lambda\in\Lambda_p}
 (1-\lambda X_p)^{-m_{i,p,\lambda}},
 \qquad m_{i,p,\lambda}\in\ZZ,
\]
where $\Lambda_p$ is any finite set of distinct nonzero complex
numbers. This includes arbitrary rational local functions regular
and equal to one at zero. Put
\[
 \mathcal N=\left\{u\in\ZZ^r:
 \left\{p:\exists\lambda\in\Lambda_p,\
       \sum_i u_i m_{i,p,\lambda}\ne0\right\}\in\mathfrak I\right\},
 \qquad d=r-\operatorname{rank}_{\ZZ}\mathcal N .
\]
\begin{main}[Euler divisors and derivatives]\label{DirThm}
For each integer $b\ge0$,
\[
 \operatorname{trdeg}_{K_{\mathfrak I}}
 K_{\mathfrak I}(\partial^j F_i:1\le i\le r,\ 0\le j\le b)
       =(b+1)d.
\]
For absolutely convergent Dirichlet series on a common right
half-plane the formula also holds over $B_{\mathfrak I}$.
In either case a single invertible integral monomial change of
the $F_i$ separates $r-d$ functions in the coefficient field
from $d$ functions with algebraically independent derivatives
of all orders, including order zero.
\end{main}

\begin{proof}
The lattice $\mathcal N$ is a subgroup by closure under finite
unions, and saturated since multiplication by a nonzero integer
does not change the exceptional set in its definition. By the
elementary divisor theorem a basis extends to a basis of $\ZZ^r$.
Replace the $F_i$ by the products with the resulting exponent
vectors. The inverse operation also uses integer powers. Both
operations recover derivatives up to order $b$ using only those
orders, by the product and quotient rules. The first $r-d$
products have prime support in $\mathfrak I$, by local cancellation.
Their derivatives have the same support restriction. Absolute
convergence persists on moving far enough right, since the
nonconstant part of each series then has absolute sum less than
one and geometric inversion applies. The remaining products have
trivial relation lattice. Thus assume $\mathcal N=0$.

For the formal assertion use coordinates $H_{i,0}=F_i$ and
$H_{i,j}=\partial^j\log F_i$ for $1\le j\le b$. This triangular
substitution preserves the generated field since the leading term
in $H_{i,j}$ is $(\partial^j F_i)/F_i$ and the other terms use
lower orders. For each prime put $D_p M_n=v_p(n)M_n$, a derivation
commuting with $\partial$. Form the column of $D_p H_{i,j}$
and divide the entries with $j=0$ by $F_i$. The resulting column
depends only on $X_p$. Indeed
$D_p F_i/F_i=D_p\log F_i$ and
$\log F_i=\sum_{p,t\ge1}\sum_{\lambda\in\Lambda_p}
 m_{i,p,\lambda}\lambda^t X_p^t/t$, with the outer sum over primes
and positive exponents. Its column coefficient at $X_p^t$ is
\[
 v(p,t)_{i,j}=(-t\log p)^j
                  \sum_{\lambda\in\Lambda_p}m_{i,p,\lambda}\lambda^t .
\]

For every $S\in\mathfrak I$ the vectors $v(p,t)$ with $p\notin S$
and $t\ge1$ span $\mathbb C^{r(b+1)}$. Otherwise a nonzero
annihilator $(c_{i,j})$ gives for every such $p$
\[
 \sum_{\lambda\in\Lambda_p}\lambda^t
 \sum_{j=0}^b(-t\log p)^j\sum_i c_{i,j}m_{i,p,\lambda}=0
 \qquad(t\ge1).
\]
Each polynomial multiplying $\lambda^t$ vanishes. To see this for
one $\lambda$, apply the product of $(U-\nu)^{b+1}$ over all
other $\nu$, where $U$ shifts $t$ to $t+1$. The other terms die
and the selected polynomial, if nonzero, keeps its degree with
leading coefficient multiplied by
$\prod_{\nu\ne\lambda}(\lambda-\nu)^{b+1}\ne0$.
Thus for some $j$ the nonzero vector $(c_{i,j})_i$ kills all
rows $(m_{i,p,\lambda})_i$ outside $S$. These integral rows have
a finite basis for their rational span. Row reduction and clearing
denominators give a nonzero integral annihilator, contradicting
$\mathcal N=0$.

Suppose a polynomial relation in the $H_{i,j}$ over
$K_{\mathfrak I}$ has least total degree. All its coefficients
are killed by $D_p$ outside one $S\in\mathfrak I$, the finite
union of the supports of numerators and denominators. Choose
$r(b+1)$ independent vectors $v(p,t_p)$ outside $S$ with
distinct primes, successively adding the primes already chosen
to the excluded set. The normalised Jacobian determinant has
nonzero coefficient at $\prod_p X_p^{t_p}$ over the chosen
primes, precisely the determinant of these vectors by the
single-variable column property. Hence the original Jacobian
is invertible over the fraction field. Differentiating the
relation by the chosen $D_p$ shows that every partial derivative
of its polynomial vanishes upon evaluation. At least one partial
is a nonzero polynomial of smaller degree, a contradiction.

For the analytic assertion, derivatives of absolutely convergent
series converge absolutely a little farther right. Clear all
denominators in a proposed nonzero relation in the original jets.
Expand its finitely many meromorphic factors in a complex vector
space basis $\phi_1,\ldots,\phi_a$ of their span, including products
that arise on expansion. Each basis function has $T(r,\phi)=o(r)$
by the sum and product inequalities. We obtain
$\sum_k\phi_k(s)G_k(s)=0$, where each $G_k$ is a polynomial in
the jets with absolutely convergent coefficients supported in
the ideal, and at least one such polynomial is nonzero.
The coefficient uniqueness lemma of Chiang and Feng
\cite[Lemma 4]{CF}, also stated in \cite[Lemma 4.1]{Nagoshi},
applies on this common right half-plane and gives
$\sum_k\phi_k(s)[M_n]G_k=0$ identically for every $n$.
Linear independence of the $\phi_k$ therefore forces all formal
series $G_k$ to vanish, contradicting the formal assertion.
\end{proof}

The argument treats signed multiplicities and imposes no uniform
bound on local degrees. Calling the parameters $\lambda$ the local roots, suppose they all have modulus $p^w$
for a fixed real $w$. Then replacing a tuple by its translates
$F_i(s+h)$ at distinct real $h$ adds the ranks for the different
shifts. Their sets of roots have distinct moduli $p^{w-h}$.
The same conclusion holds whenever the root sets for distinct
shifts are disjoint outside a set in $\mathfrak I$.

\begin{corollary}[Complex shifts]\label{six}
For local parameters algebraic over $\QQ$ with common modulus
$p^w$ at each $p$, the ranks add across arbitrary distinct
complex shifts. This applies also to different subtuples
selected at the different shifts.
\end{corollary}
\begin{proof}
Two shifts differing by $z\ne0$ can give the same local parameter
only if $\Re z=0$ and $p^z$ is algebraic. At most two primes can
do so. Otherwise take the independent numbers $1,z$ and the three
rationally independent real logarithms of these distinct primes.
All six exponentials of pairwise products would be algebraic,
contrary to the six exponentials theorem
\cite[Theorem 2.1]{Wald}. In a finite relation the collision
primes over all pairs of shifts therefore form a finite set.
Outside it the multiplicity matrix separates into disjoint
blocks. Inside each block the common scaling by $p^{-h}$
preserves precisely the original multiplicities.
\end{proof}

\section{Frobenius components and isogenies}\label{frob}
For a set $P$ of positive upper density, we determine the rank
of Theorem~\ref{DirThm} for $\mathfrak I_P$ geometrically.
For comparison, Yoshikawa \cite[Theorems 1.1--1.3 and 4.8]{Yosh} treats
linear independence with derivatives and algebraic independence
of the undifferentiated Hasse--Weil functions. In the positive
density setting, joint connectedness permits one to detect
isogenies there. We give a component formula for arbitrary
monodromy, and a uniform lower bound assuming only individual
connectedness. We allow finite character twists and use all
orders of derivatives simultaneously.

\subsection{The component matrix}
Let $\rho_1,\ldots,\rho_r$ be continuous semisimple representations
of $\Gal(\overline\QQ/\QQ)$ over a common finite extension $L$
of $\QQ_\ell$, unramified outside a common finite set.
Take the Zariski closure $G$ of their joint image, working over
$\overline L$. Use local factors
$\det(1-X_p\rho_i(\operatorname{Frob}_p))^{-1}$ with arithmetic
Frobenius and omit the ramified primes and $\ell$.
Use one embedding into $\mathbb C$ of the field generated by the
countably many local eigenvalues. This exists by choosing a
transcendence basis and extending to the algebraic closure.
All relations of local polynomials are unchanged by this choice.

Call a connected component $C$ of $G$ visible if the primes of $P$
with Frobenius in $C$ or a conjugate component have positive upper
density among all primes. At the generic point $g_C$ factor
\[
 Q_{i,C}(X)=\det(1-X\rho_i(g_C))
\]
over the function field $\overline L(C)$. Here $\rho_i$ also
denotes the corresponding projection. For each visible $C$ and
each distinct irreducible factor, normalised to have constant term
one, place a row of its multiplicities in the $r$ polynomials
into a single integer matrix $D_P$. Conjugate repetitions may
be discarded.

\begin{main}[Visible components]\label{matrix}
The Euler relation lattice is the integral kernel of $D_P$.
In particular the order-$b$ transcendence degree is
$(b+1)\operatorname{rank}D_P$ under the respective hypotheses of
Theorem~\ref{DirThm}. When $P$ is all primes the matrix rank is the
rank of the classes of the semisimple representations in the
Grothendieck group, the free abelian group on simple constituents.
\end{main}
\begin{proof}
For $u\in\ZZ^r$ put $u_i^\pm=\max(\pm u_i,0)$. The condition
\[
 \prod_i\det(1-X\rho_i(g))^{u_i^+}
 =\prod_i\det(1-X\rho_i(g))^{u_i^-}
\]
is a closed conjugation-invariant locus $Z_u$ in $G$, obtained by
equating polynomial coefficients. A component is contained in it
exactly when its rows kill $u$, by unique factorisation and the
constant terms. Every component contains a point of the joint
image by density, so every component is defined over $L$.

By algebraic Chebotarev \cite[Theorem 3]{Rajan}, a closed
conjugation-invariant locus containing no component has Frobenius
density zero. Apply this to the intersection of $Z_u$ with the
union of those components it does not contain. Consequently on a
visible class of components either the equality holds everywhere
or it fails on a set of positive upper density in $P$. The union
of invisible classes meets $P$ in density zero. This proves the
kernel formula. For all primes every component is visible by
finite Chebotarev applied to the component quotient. Equality on
all components gives equality of traces of the two direct sums,
hence isomorphism by the character criterion for semisimple
representations in characteristic zero. The converse follows
by taking characteristic polynomials.
\end{proof}

\begin{example}[Transpositions]
For an $S_3$-extension choose the primes with transposition
Frobenius. The trivial, sign and standard representations give
$1-X,1+X,1-X^2$, respectively. The component matrix has rows
$(1,0,1),(0,1,1)$. Thus the order-$b$ degree is $2(b+1)$.
Looking only at the first traces would give a single row
$(1,-1,0)$. Over all primes the degree is $3(b+1)$.
\end{example}

\begin{corollary}[Artin functions]\label{artin}
Let $\chi$ run through the irreducible complex characters of a
finite Galois extension of $\QQ$. For any distinct complex shifts
$h$ the functions $L(s+h,\chi)$ and all their derivatives are
algebraically independent over $B_{\mathfrak I_P}$ for $P$ all primes.
\end{corollary}
\begin{proof}
For one shift, an integral relation of local polynomials outside
density zero holds on every conjugacy class by finite Chebotarev,
after undoing the common scaling $X_p\mapsto p^{-h}X_p$.
Linear independence of irreducible characters kills the relation
by comparing linear coefficients. For two shifts with nonzero
difference $z$ a collision requires $p^z$ to be a root of unity.
This is possible only if $\Re z=0$ and
$(\Im z)\log p/(2\pi)\in\QQ$. Two such primes would have
rational ratio of logarithms, impossible by unique factorisation.
Every relation uses only finitely many shifts. Theorem~\ref{DirThm}
applies, since the finite ramified factors and their derivatives
are allowed coefficients and the products converge absolutely
sufficiently far right.
\end{proof}

Bauer \cite[Theorem 1.1]{Bauer} established joint universality
for independent Artin characters, implying independence of
unshifted jets over constants by Cauchy estimates and interpolation
of prescribed finite jets with nonzero constant terms by
exponentials of polynomials. Cimpoea\c{s} and Nicolae \cite[Corollaries 8--9]{CN}
give linear independence with derivatives and algebraic
independence without derivatives over meromorphic functions of
order less than one. For shifts of a single automorphic function
see Nagoshi \cite[Theorem 1.6]{Nagoshi}. The argument above uses
only local polynomials in a half-plane of absolute convergence.

\subsection{Individual connectedness}
We first prove the group-theoretic point behind the lower bound.
All algebraic groups in the lemma are over an algebraically
closed field of characteristic zero.
\begin{lemma}\label{central}
Let $G$ be a closed subgroup of a product of connected reductive
groups $G_i$ and a finite group, projecting onto each $G_i$.
Suppose $H=G^\circ$ is reductive. Then each component of $G$
has a representative centralising $H$. For any positive multiple
$N$ of the exponent of $G/H$, the image of each component under
$g\mapsto g^N$ is dense in $H$.
\end{lemma}
\begin{proof}
The projection $\pi_i(H)$ has finite index in $G_i$, hence equals
$G_i$ by connectedness and closedness of algebraic group images.
The joint map of $H$ to the connected factors is faithful since
the finite projection is trivial there. Fix $g\in G$. On each
quotient $G_i$ its conjugation acts by the inner automorphism
of $\pi_i(g)$.

Write $\mathfrak h=\operatorname{Lie}H$ as its centre plus the
sum of its simple ideals, using reductive structure theory
\cite{Milne}. The centre projects to centres and is fixed
pointwise by conjugation, by joint faithfulness. For each simple
ideal choose an $i$ with nonzero projection. Its image is a
simple ideal of $\operatorname{Lie}G_i$, and the projection is
an isomorphism onto that ideal. Other simple ideals project to
zero or distinct commuting simple ideals, since the chosen image
has zero centre. Inner automorphisms of $G_i$ preserve each
simple ideal and act on it by inner automorphisms, as its adjoint
quotient is the product of the corresponding adjoint simple
groups. The conjugation action permutes the simple ideals of
$\mathfrak h$. The chosen projection therefore forces each
individual ideal to be fixed and its induced automorphism to be
inner. Since $H$ surjects onto the product of its own adjoint
simple groups, a single $h_0\in H$ realises all these actions.
Then $\gamma=h_0^{-1}g$ acts trivially on $\mathfrak h$.
Its centraliser in $H$ has the full Lie algebra and is smooth
in characteristic zero, so connectedness gives that it is $H$.

Finally $(\gamma h)^N=\gamma^N h^N$ with $\gamma^N\in H$.
The power map on $H$ has derivative $N$ times the identity at one,
hence is dominant. Translation by $\gamma^N$ preserves density.
\end{proof}

\begin{corollary}[Extremal isogeny rank]\label{abelian}
Let $A_i/\QQ$ be abelian varieties and $\eta_i$ finite-order
characters of $\Gal(\overline\QQ/\QQ)$. Assume that for one common
$\ell$ each untwisted rational Tate module has connected algebraic
monodromy. Let $m$ be the rank over $\QQ$ of the matrix counting
the multiplicities of the geometrically simple isogeny factors
in the $A_i$ over $\overline\QQ$. For the Hasse--Weil products
of $A_i$ twisted by $\eta_i$, and every $b\ge0$,
\[
 \min_{\overline\delta(P)>0}
 \operatorname{trdeg}_{B_{\mathfrak I_P}}
 B_{\mathfrak I_P}\big(L^{(j)}(s,A_i\otimes\eta_i):
                    1\le i\le r,\ 0\le j\le b\big)=(b+1)m .
\]
For all primes and trivial characters the same degree equals
$(b+1)$ times the analogous rank of simple isogeny factors over
$\QQ$, with no connectedness assumption.
\end{corollary}
\begin{proof}
Use the joint group $G$ of the untwisted modules and the tuple
of characters as an additional finite projection. The proof of
Theorem~\ref{matrix} works verbatim with this group and the
twisted representations on it. The rational Tate modules are
semisimple by Faltings \cite{Fal}, and $H=G^\circ$ is reductive.
Indeed the unipotent radical is normal in $G$ and its fixed space
in each irreducible summand is nonzero and $G$-stable, hence full.
The ambient connected factors are reductive by the same argument.
The products converge absolutely for $\Re s>3/2$ by the Weil
bounds. Finitely many local factors may be omitted.

At least one component is visible. A relation on it equates
characteristic polynomials of two direct sums there. Raising
all eigenvalues to the $N$th power gives equality on its power
image, hence on $H$ by Lemma~\ref{central}. The twists disappear
on $H$. The inverse image of $H$ cuts out a finite Galois
extension. Enlarge this field so that all geometric factors,
decompositions up to isogeny and the isogenies identifying
equivalent factors are defined. Such a finite extension exists
because only finitely many varieties and morphisms are involved.
The restricted Galois image remains dense in $H$, since a
connected group is not a finite union of proper closed cosets.
Equality of the semisimple modules there is equivalent by
Faltings' isogeny theorem to isogeny of the direct-sum products
over this extension, hence to equality of the geometric
multiplicity vectors. Here one may descend a module isomorphism
after scalar extension by observing that the invertible elements
in the intertwining space form a nonempty open set defined over
the infinite ground field $\QQ_\ell$.

Thus the relation lattice is contained in the geometric kernel.
Equality is attained by taking the primes splitting completely
in the component extension, a positive-density set on which
only $H$ is visible. For the last assertion use
Theorem~\ref{matrix} and Faltings over $\QQ$ itself.
\end{proof}

For a common list of $t$ distinct complex shifts on each variety,
both ranks in Corollary~\ref{abelian} acquire a factor $t$ by
Corollary~\ref{six}, since the good local eigenvalues are algebraic
of modulus $p^{1/2}$. The prime set attaining the minimum is unchanged.

The individual connectedness hypothesis matters. Take
$y^2=x^3-x$ and $y^2=x^3+1$. Their geometric endomorphism
algebras are the distinct imaginary quadratic fields generated
by the extra automorphisms of orders four and three, respectively,
so the curves are geometrically nonisogenous. For
$p\equiv11\bmod12$ both traces vanish. In the first quadratic
character sum the terms at $x$ and $-x$ cancel, while in the
second cubing permutes the field. Both local polynomials are
$1+pX^2$. The rank for these primes is one although $m=2$.

\section{Distinguishing local and global blocks}\label{limits}
Suppose the reciprocal polynomials of Section~1 come at almost
all primes from one symplectic similitude representation with
Zariski closure $\GSp_{2g}$ at one auxiliary coefficient prime,
and multiplier $p^w$ at the specified Frobenius elements. Either
consistent Frobenius convention works by inversion. In rank ten
we use the full-group cases of \cite{F}. We impose no assumption
on existence of a summand at another place.

At each good prime independently order and orient the pairs and put
$x_{i,p}=\alpha_i/p^{w/2}$, taking positive square roots.
For $f=\sum_{u\in\ZZ^g} c_u X^u$ an integral Laurent polynomial
in $g$ variables put
\[
 \mathcal E_f(s)=\prod_{p\ {\rm good}}\prod_u
 (1-x_p^u p^{-s})^{-c_u},\qquad x_p^u=\prod_i x_{i,p}^{u_i}.
\]
Here $X_i$ are Laurent variables distinct from the earlier prime
variables. Since $|x_p^u|=1$, these Dirichlet expansions converge
absolutely for $\Re s>1$. Let $\mathcal W$ act by permutations
and independent inversions. For fixed $1\le k<g$ put
\[
 Z_i=X_i+X_i^{-1},\qquad A=\sum_{i\le k}Z_i,\qquad
 B=\sum_{i>k}Z_i .
\]
\begin{main}[Arbitrary local selections]\label{selection}
For $\overline\delta(P)>0$ and any choice of labellings,
the transcendence degree of the jets through order $b$ of a
finite tuple $\mathcal E_{f_i}$ over $B_{\mathfrak I_P}$ is
\[
          (b+1)\dim_{\QQ}\operatorname{span}_{\QQ}\{f_i\}.
\]
For complex translates add the dimensions separately for each
shift. In particular all functions
\[
 \mathcal E_{A^{2a}B^{2c}}(s+h),
 \qquad a,c\in\ZZ_{\ge0},\quad a+c>0,\quad h\in\mathbb C,
\]
and all their derivatives are algebraically independent even
after adjoining to $B_{\mathfrak I_P}$ all complex translates of
$\mathcal E_f$ for $\mathcal W$-invariant $f$ and all their
derivatives.
\end{main}

\begin{proof}
Any fixed finite set of distinct monomials has distinct values
simultaneously for all labellings outside a set of density zero.
Indeed let $\Delta$ be all nonzero differences of exponent vectors,
completed under signed permutations. On the diagonal torus of
$\GSp_{2g}$ write the paired eigenvalues as $a_i,q/a_i$, with
$q$ the multiplier. The function
\[
       \prod_{v\in\Delta}\left(\prod_i(a_i^2/q)^{v_i}-1\right)
\]
is nonzero as a Laurent polynomial, since every $v$ is nonzero.
It is invariant under permutations and swapping members of a pair.
It extends to a regular class function on the group.
Indeed invariance under one swap pairs powers of $a_i$ into
multiples of $a_i^m+(q/a_i)^m$, a polynomial in $a_i+q/a_i$
over $\QQ[q,q^{-1}]$ by recurrence. Repeat in all variables and
use the elementary symmetric functions of the pair sums. They
are polynomial in the characteristic coefficients and $q$, by
comparing descending powers in $X^g R(X+q/X)$. The inverse
multiplier is regular, proving the extension even at repeated roots.

A collision forces this function to vanish by squaring the
monomial equality. The locus is proper and conjugation invariant.
Connectedness and algebraic Chebotarev give density zero,
independently of labelling. Apply this to the union of supports
of the $f_i$. Elsewhere the multiplicity rows are exactly the
coefficient rows indexed by monomials. Since $P$ has positive
upper density, Theorem~\ref{DirThm} gives the rank formula.
Complex translates are covered by Corollary~\ref{six}, since
the normalised roots are algebraic of modulus one.

Finally $Z_1,\ldots,Z_g$ are algebraically independent, since
each $X_i$ is algebraic over the field generated by these $g$
elements. We claim
\[
       \mathbb C[A^2,B^2]\ \cap\
       \mathbb C[X_1^{\pm1},\ldots,X_g^{\pm1}]^{\mathcal W}
       =\mathbb C .
\]
Swapping a variable in the first block with one in the second
replaces $(A,B)$ by $(A+t,B-t)$, where $t$ is the difference
of their $Z$-values. The forms $A,B,t$ are independent, since
at least one block has another variable. An invariant polynomial
in $A,B$ is therefore a polynomial in $A+B$ by setting $t=-A$.
Evenness in $A$ makes it constant by differentiating at $A=0$
with $B$ free. The displayed nonconstant monomials in $A^2,B^2$
are independent modulo the invariant subspace. In every finite
collection the rank formula thus increases by the number of added
jet variables when complete jets through a common order are
adjoined. Any relation uses finitely many generators and orders,
which proves the last claim.
\end{proof}

For $g=5$, $k=2$, a genuine split $V\oplus W$ into ranks four
and six with the same multiplier would give precisely these
Euler factors for
$\operatorname{End}(V)^{\otimes a}\otimes
\operatorname{End}(W)^{\otimes c}$. The normalised eigenvalues
in each block are closed under inversion, so their pairwise
quotients give the corresponding squared character.
The conclusion holds equally for \emph{every} choice of two
pairs at every prime. Thus testing polynomial relations among
these jets over the enlarged field cannot by itself certify
that the chosen blocks fit together globally.

\section{A separate rank-ten interval calculation}
We record precisely the mathematical input for the application.
For the reciprocal family of \cite{F} use the semisimplicity,
structure and good-reduction rows established there. At the new
coefficient primes, the only alternative to $\GSp_{10}$ is a
symplectic $4+6$ split with common multiplier. At good primes $p$
the degree-ten polynomial has the form
$X^5R_p(X+p^3/X)$ with $R_p$ monic integral of degree five.
For $\ell<10^{10}$ we use \cite[Theorem J and Section 19]{F}.
The quadratic-divisor exclusion and the two modular implementations
also come from that work. The additional computation covers precisely
$10^{10}\le\ell<4\cdot10^{10}$ in seven consecutive intervals.

\begin{proposition}[Finite extension of the range]\label{prop:range}
With the preceding inputs and the computation below, algebraic
monodromy is $\GSp_{10}$ at all $1\,711\,955\,433$ coefficient primes
below $40\,000\,000\,000$ for the reference fibre and the
nondegenerate rational reciprocal tuples with the same ordered
unit reductions at all primes from $11$ to $211$.
\end{proposition}
\begin{proof}
A four-dimensional block forces a monic quadratic divisor of $R_p$
over $\QQ_\ell$ for any tested $p\ne\ell$. Indeed the eigenvalues
pair with product $p^3$, including at a fixed eigenvalue of this
pairing, where the generalised eigenspace is symplectic of even
dimension. The multiset of the two pair sums is Galois stable.
Its polynomial is integral since its roots are integral and
$\ZZ_\ell$ is integrally closed. Reduce modulo $\ell$ and write
$f=R_p\bmod\ell$. Define
\[
 h=\deg\gcd(f,X^{\ell^2}-X).
\]
The second polynomial is squarefree with precisely the monic
irreducible factors of degrees one and two over $\FF_\ell$. Thus
$h=0$ excludes a quadratic divisor, as does $h=1$ when
$\gcd(f,f')=1$, since this also excludes a repeated linear factor.

We used the first successful row in increasing order of $p$ on
$10^{10}\le\ell<40\cdot10^9$. Put $B_0=10^9$. The first three records are as follows. The final column gives the largest row needed.
\[
\begin{array}{c|r|r|r}
\ell/B_0 &\text{primes}&\text{misses}&\max p\\\hline
[10,12)&86\,503\,340&0&173\\
{}[12,16)&171\,243\,970&0&173\\
{}[16,20)&169\,406\,895&0&167
\end{array}
\]
Together with $455\,052\,511$ primes below $10^{10}$ this gives $882\,206\,716$ primes below $20B_0$. The two implementations described
below compared their decisions on each surviving input at each
row. The four remaining intervals give the following counts.
Put $H=2^{35}$.
\[
\begin{array}{c|rrrr}
 p &[20B_0,25B_0)&[25B_0,30B_0)&[30B_0,H)&[H,40B_0)\\\hline
11\text{--}43&206\,441\,358&204\,707\,770&177\,332\,121&228\,054\,230\\
47\text{--}97&3\,330\,668&3\,302\,287&2\,860\,679&3\,685\,385\\
101\text{--}163&8\,659&8\,461&7\,549&9\,536\\
167\text{--}251&4&3&4&3\\\hline
\text{total}&209\,780\,689&208\,018\,521&180\,200\,353&231\,749\,154
\end{array}
\]
The highest first successes are at $173$, $193$, $173$ and $167$, respectively.
The earlier computation used rows through $211$, so the family
conditions are unchanged. Adding $882\,206\,716$ gives the result.
The congruence classes of the
seven free parameters are infinite arithmetic progressions by the
Chinese remainder theorem. A polynomial vanishing on their product
vanishes by induction on the variables, giving Zariski density after
restriction to the nondegenerate open set.
\end{proof}

\section{Verification of the interval certificates}\label{cert25}
For the three ranges ending at $12$, $16$ and $20$ billion, \texttt{before12}, \texttt{before16} and \texttt{before20} contain the rows, modular tests, totals and verification scripts. Each uses the same exclusion by the degree of a polynomial gcd. The constants in the four-range description below refer only to the last four intervals.
The directories \texttt{interval}, \texttt{interval2},
\texttt{interval3} and \texttt{interval4} include the input coefficients,
two modular polynomial routines adapted from \cite{F}, the
sieve receipt, the output table and the independent checks. The
coefficient rows are inputs and were not recomputed here. The GPU
prime stream from PrimeLabCUDA was compared integer by integer to
a segmented host sieve with trial primes through $160000$,
$180000$, $190000$ and $201000$, respectively, whose
squares exceed the corresponding upper endpoints. A final read checks exhaustion.
Each block contains at most $524288$ primes. The GPU computes
$X^\ell\bmod f$, then composes that polynomial with itself.
One routine uses Montgomery products, convolution, and the Euclidean
algorithm without division. The other uses fused multiply-add,
Horner products and the nullity of the multiplication matrix.
The latter equals the gcd degree since the kernel consists of
multiples of $f/\gcd(f,g)$ modulo $f$ for multiplier $g$.

The Montgomery radix is $2^{64}$, the reduction quotient before
correction is below $2\ell$, and shifts by 24 bits after reduction
are safe since $\ell<2^{36}$. In the other routine the operands are
exact binary64 integers. The product is below $2^{72}$ and rounding
loses at most $2^{18}$ in absolute value. Fused subtraction recovers
that error exactly. The rounded product times a rounded reciprocal
differs from the true quotient by at most $4\cdot2^{-53}2^{36}<
10^{-4}$. Thus for its nearest integer $k$ the signed remainder has
absolute value below $0.501\ell$. Subtracting $k\ell$ from the
rounded product by a fused operation also gives an exactly
representable integer. Adding back the error and correcting a
negative sign suffices. No fast-math flag is used.

The independent count and prime sum use the distinct floor quotients
of $N$. Initially count and sum integers from 2 through each
quotient $x$. At a prime $p$ and $x\ge p^2$, in descending order,
subtract the count between $p$ and $\lfloor x/p\rfloor$ and $p$
times the corresponding sum. These are exactly the composites of
least prime factor $p$. The four interval sums obtained by differencing are
$4\,719\,242\,496\,726\,753\,441$,
$5\,719\,850\,637\,015\,934\,989$,
$5\,798\,449\,678\,452\,493\,089$ and $8\,615\,712\,860\,427\,378\,768$. FLINT repeated the two
boundary windows of width one million per interval, covering
$331\,782$ primes by two successive exponentiations. It also
recomputed the first successful row for each of the thirty-nine
primes needing a row at or beyond $157$. These checks are
additional to the two implementations over the whole range.

\section{A proportion of witnesses, uniform over prescribed samples}\label{many}
We give a quantitative statement about the supply of witnesses
rather than just the set of exceptional coefficient primes.
It applies even after the removal of a substantial fraction
of useful tests. The exceptional scale for the existence of
one witness is already in \cite{F}. The new point here is
a simultaneous frequency estimate with the parity bias retained.

Fix $0<\delta\le 1/10$, put $L=\log\log X$ and
$Y=\exp((\log X)^\delta)$. Use the reference fibre and the
large-image and field multiplicity inputs verified in
Section~\ref{app}. Let $\mathcal P$ be the good primes up to $Y$.
For $\ell>Y$ and $p\in\mathcal P$ say that $p$ witnesses
$\ell$ when $R_p$ modulo $\ell$ is separable of type $(5)$
or $(4,1)$. Put $\eta_{p,\ell}=1$ if the discriminant of
$R_p$ is a nonzero square modulo $\ell$, and $-1$ if a
nonsquare. Assign $1$ artificially at a zero discriminant.
Write $b(1)=2/5$, $b(-1)=1/2$.

\begin{main}\label{manythm}
Fix $0<\rho\le1$. There is $c>0$ such that for any prescribed
family of at most $\exp(cL^2)$ subsets $S\subseteq\mathcal P$,
each of size at least $\rho\pi(Y)$, one has simultaneously
\begin{equation}\label{manyfrequency}
 \frac{\#\{p\in S:p\ \text{witnesses }\ell\}}{|S|}
 =
 \frac{1}{|S|}\sum_{p\in S}b(\eta_{p,\ell})
       +O_{\rho,\delta}\big((\log X)^{-\delta/400}\big)
\end{equation}
outside $O_{\rho,\delta}(X\exp(-cL^2))$ primes $\ell\le X$,
counting $\ell\le Y$ as exceptions.
In particular each such sample has at least a proportion
$2/5-o(1)$ of witnesses. The sample family may depend on $X$
but must be fixed before selecting $\ell$.
\end{main}

\begin{proof}
Discard the nongeneric primes in the moving-field estimate of
Section~\ref{app}. Their relative contribution to \eqref{manyfrequency}
is $O_\rho(1/U(Y))$. Discard also all coefficient primes dividing
any nonzero discriminant among the generic polynomials. The
total number discarded at this step is $O(Y\log Y)$, by the
coefficient bounds and hence the polynomial growth of each
discriminant. This is negligible at the stated scale.

On each remaining splitting field, take the indicator of the
two witness types minus $b$ of the sign. The function is bounded
by one and has mean zero conditional on sign: there are $24$
five-cycles among the $60$ even permutations and $30$ four-cycles
among the $60$ odd ones. This also holds when only the even
group occurs. On a compositum of distinct fields the product
of the alternating groups is present by Lemma~\ref{fields}.
It equals the derived subgroup since it is perfect and the
remaining quotient is abelian. Conditional on a coset of this
subgroup the permutations in distinct fields are independent.
No independence of their signs is asserted.

Fix a sample and let $T_\ell$ be the sum of these centred
functions at Frobenius over its retained entries, divided
by the original $|S|$. Let $k=\lfloor L/100\rfloor$ for large
$X$. Each tuple in the expansion of $T_\ell^{2k}$ uses a
Galois compositum of degree $n\le120^{2k}$. Its ramification
is supported on the prime factors of the corresponding
polynomial discriminants, of total logarithmic size
$O(k\log Y)$. The local different bound
$v_q(D)\le n(1+v_q(n))$ for the absolute field discriminant $D$
follows by passage to a maximal unramified subfield locally and
differentiation of an Eisenstein polynomial for a uniformiser.
Indeed the derivative terms have distinct valuations modulo
the ramification index, and the leading one has valuation
$e-1+ev_q(e)$ with $e\mid n$. Consequently
\[
 \log(Dn^n)\ll n(k\log Y+\log n)\le(\log X)^{1/3}
\]
for large $X$, since $2\log(120)/100+\delta<1/3$.

If some field appears just once, the tuple product has mean
zero on every derived coset by the conditional independence.
Use the class-function estimate of \cite{F} (the lemma entitled
\emph{A class function estimate} in the two-stage sieve, based on
\cite[Theorem 1.4]{TZ}). For a bounded class function of modulus
at most one with those zero means and the displayed discriminant
bound, the unramified prime sum is
$O(X\exp(-c_0(\log X)^{1/3}))$. Here the centering kills both
the constant and any exceptional linear character. Omitting
all the additional excluded primes costs $O(Y\log Y)$ per
tuple, and the normalised tuple weights sum to at most one.

For all other tuples there are at most $k$ distinct fields.
The largest sample mass of a field is
$M\ll_\rho U(Y)^{-1}$ by the same moving-field estimate.
For a given partition into $r$ equality blocks, summing
independently over possible fields bounds its mass by
$M^{2k-r}$, since a block of size $j$ contributes at most
$M^{j-1}$. There are at most $(2k)^{2k}$ partitions. Thus
\[
 \sum_{\ell\ {\rm retained}} T_\ell^{2k}
 \ll X(2k)^{2k} M^k+
       X\exp(-c_0(\log X)^{1/3})+Y\log Y .
\]

The bound on the largest mass gives
\[
 \log M\le-(\delta/100)L+O_{\rho,\delta}(\log L).
\]
Dividing by $(\log X)^{-2k\delta/400}$ gives
$O_{\rho,\delta}(X\exp(-c_1 L^2))$ exceptions for this sample,
for some $c_1>0$. The deleted nongeneric mass is smaller than
the target error. Choose $0<c<c_1/2$ and sum over the prescribed
family. This proves the assertion.
\end{proof}
The two types are unchanged by inversion of Frobenius. Each
such row excludes a quadratic factor. The estimate controls
many tests for almost all coefficient primes, with no implication
of a finite exceptional set.

\section{Adjoint traces on a set of positive density}
\label{sec:adjointcomparison}
Let $F$ be a number field, let $G_F$ denote its absolute Galois
group, and let $k_\ell=\overline{\mathbb Q}_\ell$. All representations
below are continuous, defined over finite extensions of the respective
coefficient fields $\mathbb Q_\ell$, and unramified outside finite sets.
Algebraic envelopes are taken over algebraically closed coefficients.
Use the same Frobenius convention for both traces. For a set $S$ of
finite places write
\[
 \overline d(S)=\limsup_{x\to\infty}
 \frac{\#\{v\in S: N v\le x\}}{\#\{v: N v\le x\}},
\]
where $N v$ is the residue cardinality.

\subsection{A comparison at a single coefficient prime}
The following criterion detects the full adjoint group from one
polynomial relation. The relation can hold on a different set of
positive upper density for each coefficient prime.

\begin{main}[Polynomial comparison of adjoint traces]
\label{thm:adjpoly}
Let $\mathcal A,\mathcal B$ be simple nonabelian Lie algebras over
$k_\ell$ of dimensions $d$ and $e$ respectively, with $e\le d$.
Write $\operatorname{Int}$ for the connected group of inner
automorphisms. Let
\[
 U:G_F\longrightarrow\operatorname{Int}(\mathcal A),\qquad
 V:G_F\longrightarrow\operatorname{Aut}(\mathcal B)
\]
act on the indicated Lie algebras. Assume that $U$ has Zariski
dense image. Set $a_v=\operatorname{tr} U(\operatorname{Frob}_v)$
and $b_v=\operatorname{tr} V(\operatorname{Frob}_v)$ at the common
unramified places. Suppose that $P\in k_\ell[X,Y]$ satisfies
\[
  P(X,b)\ne 0\ \text{in }k_\ell[X]\ \text{for every }b\in k_\ell,
       \qquad \overline d\{v:P(a_v,b_v)=0\}>0.
\]
Then $e=d$ and there is a Lie algebra isomorphism
$T:\mathcal A\to\mathcal B$ with
$V(\sigma)=TU(\sigma)T^{-1}$ for every $\sigma\in G_F$.
In particular the algebraic envelope of $V$ is
$\operatorname{Int}(\mathcal B)$, and $X-Y$ divides $P$.
\end{main}

\begin{proof}
Put $A=\operatorname{Int}(\mathcal A)$ and
$B=\operatorname{Int}(\mathcal B)$. We use the standard
structure facts in characteristic zero that the derivations
of a simple Lie algebra are inner and its center is zero.
Thus $\operatorname{Lie}(A)$ identifies with $\mathcal A$
by $x\mapsto\operatorname{ad}(x)$, and likewise for $B$.
The connected groups $A,B$ are simple and centerless, of
dimensions $d,e$. The identity component of
$\operatorname{Aut}(\mathcal B)$ is $B$.

Let $J$ be the Zariski closure of $(U,V)(G_F)$, let $J^0$
be its identity component and write $p_1,p_2$ for the projections.
By algebraic Chebotarev in
\href{https://doi.org/10.1155/S1073792898000142}{C.~S.~Rajan,
\emph{On strong multiplicity one for $\ell$-adic representations},
IMRN 1998, 161--172, Theorem~3}, the closed conjugation-stable
condition
\[
 P(\operatorname{tr}p_1,\operatorname{tr}p_2)=0
\]
contains a whole component $cJ^0$. Indeed one can take a single
finite extension of $\mathbb Q_\ell$ supporting both
representations, the defining equations and the coefficients of
$P$, enlarging it to define all components. Rajan's component
count applies to the product of general linear groups. The first
projection of $J^0$ is $A$, since the image of an algebraic group
homomorphism is closed and the connected group $A$ is a finite
union of its translates.

For $K=\ker(p_2|_{J^0})$, the group $p_1(K)$ is closed and normal
in $A$. A finite normal subgroup of $A$ is central by connectedness,
and a positive dimensional one has Lie algebra a nonzero ideal.
Consequently $p_1(K)$ is trivial or all of $A$. In the latter case
on $cK$ the second trace is constant and the first runs through
the traces on $A$. These take infinitely many values. For instance
on a maximal torus the adjoint character is the rank plus the sum
of the roots as characters, and is nonconstant. This contradicts
the condition on the slices $P(X,b)$. Thus $K=1$.

We now have $d\le\dim J^0\le e\le d$. The second projection
identifies $J^0$ with $B$, since it has trivial kernel and
closed image of dimension $e$ in $B$. The first projection has
finite kernel, central in $J^0\simeq B$, hence trivial as well.
Both maps are isomorphisms in characteristic zero. The differential
of $p_2\circ(p_1|_{J^0})^{-1}$ gives a Lie algebra isomorphism
$T:\mathcal A\to\mathcal B$ under the identifications above.
Every $(u,v)\in J$ normalizes $J^0$. Conjugation by this pair on
$J^0$ projects to conjugation by $u$ and by $v$, respectively.
Differentiating and using
$v\operatorname{ad}(x)v^{-1}=\operatorname{ad}(vx)$ gives
$Tu=vT$, even away from $J^0$. This proves the assertion on all of
$G_F$ and excludes a remaining scalar twist. Finally $p_1(cJ^0)=A$,
so $P(X,X)$ vanishes at infinitely many values.
\end{proof}

\begin{remark}
The polynomial $X^m-Y^m$ works for every fixed $m\ge1$. More
generally a finite list of polynomial rules $a_v=f_i(b_v)$ suffices,
by taking the product of the $X-f_i(Y)$. The slice condition excludes
vacuous relations such as $Y-e$ for the trivial target. In
particular, for nonisomorphic simple Lie algebras of the same
dimension, every relation satisfying the slice condition has
density zero. This applies to the types $B_g$ and $C_g$ for $g\ge3$.
\end{remark}

\subsection{Transport between coefficient primes}
Fix comparison isomorphisms $k_\ell\simeq\mathbb C$. For
Theorem~\ref{thm:adjpoly} at a new prime the only transport needed
is a representation $U$ there with the required good traces and
the same connected adjoint envelope in its adjoint representation.
We record why the stronger companion statements in
\href{https://github.com/openai/math/blob/a2bbc6fd79ca/preprints/The-arithmetic-tensor-curve-December-30-2026/VI/paper.tex}{OpenAI,
\emph{The arithmetic tensor curve}, VI, Theorems~1.1 and~1.3}
suffice. In this application these statements are external inputs.
A geometric representation means one unramified outside finitely
many places and de Rham at all places over its coefficient prime.

\begin{main}[Connected envelopes from the companion rule]
\label{thm:adjtransport}
Suppose that $M$ is semisimple geometric at one coefficient
prime, with connected algebraic envelope $H$. Assume that its
tensor constructions and their simple constituents admit a
companion rule at a second prime preserving good Frobenius
polynomials outside finite sets under the comparisons, dimensions,
sums, products, duals, simple multiplicities and distinct simple
classes. Suppose that companions are semisimple and that finite
image is reflected by the rule. Then the companion $M'$ has the
same connected algebraic envelope with its defining
representation, after extension by the comparisons to $\mathbb C$.
\end{main}

\begin{proof}
The envelope $H'$ of $M'$ and $H$ are reductive: in a faithful
semisimple representation the unipotent radical fixes a nonzero
subspace of every simple constituent, and normality makes that
subspace the entire constituent. Every simple rational
representation of $H$ occurs in a tensor word in $M,M^\vee$,
and the same holds for $H'$. Indeed the entries of the matrices
and their inverses generate the coordinate ring of a closed
matrix group. Products of these entries are matrix coefficients
of tensor words. Under translations each simple representation
occurs in the coordinate ring via matrix coefficients and hence,
by complete reducibility, in one of the words.

It follows that the companion rule induces an isomorphism of
Grothendieck \emph{semirings}, matching the classes of $M,M'$.
Surjectivity follows by decomposing a word containing any given
simple constituent on the second side. If $H'$ were disconnected,
a nontrivial simple representation of its component group would
give a nontrivial finite-image simple class on the first side.
A connected algebraic group cannot have such a class. Thus $H'$
is connected. Now apply
\href{https://arxiv.org/abs/1006.3864}{D.~Kazhdan, M.~Larsen
and Y.~Varshavsky, \emph{The Tannakian formalism and the
Langlands conjectures}, Theorem~1.2}
over $\mathbb C$. The resulting isomorphism of groups identifies
the distinguished representations by its action on the semirings.
\end{proof}

In VI, Theorem~1.1, take the same curve at the two positions and
compose one correspondence with the inverse of the other. The
finite representations go to the prescribed Galois pullbacks.
A finite-image companion therefore comes from a finite-image
representation by the inverse rule. Theorem~1.3 gives the local
comparisons over a common number field. Only cofinite Frobenius
agreement is used here. If a candidate at the second prime is
already known to have the same full good Frobenius polynomials,
its semisimplification is the companion by Chebotarev and
Brauer--Nesbitt. When the companion is simple the candidate itself
is simple. The result on connected envelopes is an application of
the cited reconstruction theorem. In the positive-density problem
the additional step is the closed polynomial condition and the
dimension argument in Theorem~\ref{thm:adjpoly}.

\subsection{Symplectic and orthogonal consequences}
Let $W$ be a similitude representation with multiplier $\mu$ and
nondegenerate alternating or symmetric form. Its adjoint module
and the trace on that module at an element $g$ are
\[
\begin{array}{c|c|c}
 &\text{module}&\text{trace}\\ \hline
\text{alternating}&\operatorname{Sym}^2 W\otimes\mu^{-1}
 &\big((\operatorname{tr}g)^2+\operatorname{tr}(g^2)\big)/(2\mu(g))\\
\text{symmetric}&\bigwedge^2 W\otimes\mu^{-1}
 &\big((\operatorname{tr}g)^2-\operatorname{tr}(g^2)\big)/(2\mu(g)).
\end{array}
\]
Here $g$ denotes its linear action on $W$. Indeed the form
identifies $W^\vee$ with $W\otimes\mu^{-1}$, and the skew-adjoint
endomorphisms correspond to symmetric tensors in the alternating
case and alternating tensors in the symmetric case. The trace
identities follow by taking sums of pairwise eigenvalue products.
Both expressions are invariant under arbitrary scalar twists.

Assume that at one prime the reference adjoint is geometric with
connected full inner envelope. Assume the companion input just
stated. At each other prime it suffices to compare this scalar
with the target adjoint trace by a polynomial as in
Theorem~\ref{thm:adjpoly}, after transporting the values to the
same field. The resulting envelope contains the full symplectic
group in even dimension, or the full special orthogonal group
in dimension three or at least five. Indeed the map from the
similitude group to automorphisms of its simple Lie algebra has
scalar kernel, by irreducibility of the standard module. Its
differential on the envelope surjects onto the inner Lie algebra.
Taking commutators removes the scalar direction and gives the
whole symplectic or special orthogonal Lie algebra. Connected
subgroups in characteristic zero are determined by their Lie
algebras. An infinite multiplier then gives the full connected
similitude group. In even orthogonal dimension the component
character must be considered separately. For a disconnected
orthogonal reference one can first work over the field killing
its component character, provided the density condition is
imposed over that field.

\begin{remark}[Rank ten and the earlier all-prime argument]
The all-prime conclusion already appears in
\cite[Corollary 13.1]{ramification} with an external reciprocity input. Its proof uses the coefficient-field property
for constituents and infinitely many auxiliary images to force
ramification of fields of factors. In particular the fixed-prime
comparison of spectral data there is logically different from
transporting a whole semiring to a new prime.

For the same nondegenerate reciprocal tuples with prescribed
ordered unit reductions at $11,13,17$, take the established full
image at the coefficient prime $3$, the geometric rank-ten system,
the common good polynomials and the infinite multiplier
$\chi_\ell^{-3}$ from that argument. The adjoint module has
dimension $55$ and its traces agree outside finitely many places
for each comparison, so $P=X-Y$ suffices. This gives
$\operatorname{GSp}_{10}$ at all primes under the stated companion
input. The derived group acts irreducibly on the standard module
and on its primitive exterior square of dimension $44$
(the irreducible representation of highest weight
$\omega_2$ for type $C_5$). Removing a Tate twist does not
change irreducibility. The adjoint route uses one reference image
and also works with positive-density scalar data. It gives no
integral index, no residual image assertion and no algebraic
cycle realizing an invariant tensor.
\end{remark}

\begin{remark}[Formal scope]
The \href{https://github.com/openai/math/blob/a2bbc6fd79ca/lean/ComparatorChallenges/GaloisReciprocity.lean}{comparator,
lines 1144--1176} places existence of the automorphic atlas
and cusp data after the choice of coefficient prime and before
the comparison isomorphism. An argument using a single such
atlas across primes would need a comparison of those witnesses.
We use the common-curve companion statement in the written
Paper VI. The \href{https://math.mit.edu/~drew/arithmetic-tensor-curve/}{independent
checks reported by A.~V.~Sutherland on 1 January 2027}
concern eleven formal challenges at revision
\texttt{a2bbc6fd79ca}. They do not certify the translation of
each challenge into the corresponding prose statement or the
application to the reciprocal family here.
\end{remark}

\subsection{One coefficient prime and all fields of definition}
We use Betti--\'etale comparison, compatible with cycle classes
and transfer. Fix $\overline F\hookrightarrow\mathbb C$. For a
smooth projective $X/F$ and $0\le r\le\dim X$ put
\[
 B=H^{2r}(X(\mathbb C),\ZZ(r))/\mathrm{tors},\qquad
 B_\ell=B\otimes\ZZ_\ell,\qquad V_\ell=B_\ell\otimes\QQ_\ell.
\]
Give $B_\ell$ its \'etale Galois action. For $F\subseteq K
\subseteq\overline F$ write $C_K\subset B$ for the image of
integral cycles of codimension $r$ over $K$. Put
$C=C_{\overline F}$ and $S=(C\otimes\QQ)\cap B$.
Choose a finite Galois extension $L/F$ over which cycles
representing a basis of $C$ are defined, possible by finite
generation. Conjugating cycles acts on $C$ through
$G=\operatorname{Gal}(L/F)$, since relations modulo torsion
are detected by comparison at one prime. The rational extension
of the action preserves $S$, since membership of a rational
vector in $B$ is detected in $B_\ell$ at all primes.
Put $H_K=\operatorname{Gal}(LK/K)\subseteq G$.

\begin{mcor}[Potential Tate and a finite integral test]\label{cor:potential}
Assume the companion rule of Theorem~\ref{thm:adjtransport}
over every finite extension of $F$, with cofinite matching
for the semisimplified cohomologies. At one prime $\ell_0$
suppose the multiplicity of the trivial constituent of
$(V_{\ell_0}|_{G_E})^{\rm ss}$ equals $\operatorname{rank}C$
over one finite $E/L$ where the algebraic envelope of
$V_{\ell_0}|_{G_E}$ is connected. Then over every finite
$K/F$ and at every $\ell$ the integral Tate cokernel on
the torsion-free quotient is
\[
 D_{K,\ell}:= B_\ell^{G_K}/(C_K\otimes\ZZ_\ell)
       = (S^{H_K}/C_K)\otimes\ZZ_\ell .
\]
Rational Tate holds over every $K$. The cokernel is killed by
$|H_K|\exp(S/C)$, with exponent one for the zero group.
For $\ell\nmid |H_K|$ it equals $((S/C)\otimes\ZZ_\ell)^{H_K}$.

For a fixed $\ell$, vanishing for all $K$ is equivalent to
vanishing over $L^P$ for each $\ell$-subgroup $P\subseteq G$
up to conjugacy, including the trivial group. For simultaneous
vanishing at all primes one need only test the primes dividing
$|G|[S:C]$.
\end{mcor}
\begin{proof}
Finite-index restriction preserves a connected algebraic
envelope and hence the stable subspaces, composition factors
and their triviality. Compare $LK$ with $ELK$. Restriction to
the latter cannot decrease the number of trivial composition
factors. Their multiplicity there is $\operatorname{rank}C$,
while cycles give this same lower bound already over $LK$.

Apply the companion rule over $LK$. Matching the unit and
simple classes, with Chebotarev and Brauer--Nesbitt for the
prescribed good polynomials, gives the same trivial multiplicity
at $\ell$. Actual fixed vectors have dimension at most this
multiplicity even without semisimplicity of $V_\ell$. Cycles
already supply that many independent fixed vectors. Hence
$B_\ell^{G_{LK}}=S\otimes\ZZ_\ell$ by saturation.
Taking $H_K$-invariants commutes with flat base change, giving
the formula. Transferring cycles over $LK$ gives
$|H_K|C^{H_K}\subseteq C_K\subseteq C^{H_K}$. This proves
the bound. For $\ell\nmid |H_K|$ averaging is exact, proving
the claimed identification.

Finally take an $\ell$-Sylow subgroup $P$ of $H_K$.
The field $(LK)^P$ contains $L^P$ and has the same subgroup
$P$ acting on $S$. Classes supplied over $L^P$ therefore suffice
over $(LK)^P$. Transfer to $K$ multiplies each originally fixed
class by $[H_K:P]$, a unit at $\ell$. The reverse implication
is immediate, and conjugation transports the tests.
\end{proof}

The multiplicity hypothesis follows from semisimplicity and
rational Tate over a connectedness field at the reference prime.
The integral argument after the multiplicity comparison uses
no reciprocity. This is a reduction in fields and primes for
fixed $X,r$. It does not compute $C$ or bound all powers at once.

\section{Products of simple groups and a fourth-power test}
\label{sec:fourthtest}

\subsection{What a single scalar comparison detects}
In Theorem~\ref{thm:adjpoly} the condition on dimensions can be
removed if the conclusion is phrased as a quotient. There is a
further issue for disconnected groups: a component permuting the
simple ideals can have identically zero trace.

\begin{main}[Detection of semisimple quotients]\label{thm:visible}
Let $\mathcal A,\mathcal B$ be nonzero semisimple Lie algebras
over $k_\ell$, of dimensions $d,e$. Suppose $U,V$ take values
in their respective automorphism groups and that the envelope
of $U$ contains $A=\operatorname{Int}(\mathcal A)$. Use the trace
and polynomial conditions of Theorem~\ref{thm:adjpoly}.
For each orbit of the action of $U(G_F)$ on the simple ideals of
$\mathcal A$, require that the places satisfying the polynomial
condition where $U(\operatorname{Frob}_v)$ fixes at least one
ideal in that orbit still have positive upper density.
This last requirement is automatic for an inner action.

Write $D$ for the envelope of $V$. There is a surjective
algebraic group homomorphism $D\to\overline{U(G_F)}^{\,\rm Zar}$
carrying $V$ to $U$. In particular $e\ge d$. If $e=d$ the
isomorphism and divisibility conclusions of
Theorem~\ref{thm:adjpoly} hold, with the envelope of $V$
conjugate to that of $U$.
\end{main}
\begin{proof}
Use $J,p_1,p_2$ as in the earlier proof. Then $p_1(J^0)=A$.
The image $N=p_1(\ker p_2)$ is closed and normal in $p_1(J)$.
If $N^0$ is nontrivial it contains an inner simple factor, hence
all factors of its orbit. The component condition on that orbit
is closed and conjugation stable, being a union of components.
Rajan's theorem gives a component $cJ^0$ on which both conditions
hold. Choose a factor in that orbit fixed by $p_1(c)$. Varying
only that factor in $N^0$ leaves the second trace on the translate
constant. Here $(N^0,1)\subset J^0$ by the definition of $N$.
The first trace varies by the function $x\mapsto
\operatorname{tr}(E\operatorname{Ad}(x))$, where $E$ is an
invertible automorphism of the fixed simple ideal. This function
cannot be constant. Indeed the matrices $\operatorname{Ad}(x)$
span the full matrix algebra by irreducibility and Burnside's
theorem. Constancy and right translation by $y$ would yield
$\operatorname{Ad}(y)E=E$ for every $y$ by trace duality.
This contradicts simplicity. The slice condition therefore
rules out $N^0\ne1$.

The finite normal subgroup $N$ centralizes $A$, whose centralizer
in $\operatorname{Aut}(\mathcal A)$ is trivial by differentiation.
Thus $p_2$ identifies $J$ with $D$, giving the quotient.
When $e=d$, $D^0=\operatorname{Int}(\mathcal B)$ and the
quotient on identity components is an isomorphism by
centerlessness. Differentiating as in
Theorem~\ref{thm:adjpoly} intertwines the actions on every
component. On the component just used, or any supplied by
the orbit hypothesis, the common trace varies by the same
matrix argument. Hence $P(X,X)=0$.
\end{proof}

For example, in a product of two identical simple factors all
elements of the component interchanging the factors have trace
zero. On such a component the equation $X=0$ alone conveys no
information about a second representation.

\subsection{Potential classes and the one multiplicity to compare}
Let $X/F$ be smooth, projective and geometrically connected of
dimension $d\ge1$ over a number field. Write
\[
 W=\bigoplus_{i=0}^{2d} H^i(X(\mathbb C),\QQ),\qquad
 T=\QQ(1),\qquad V=W\oplus T .
\]
Use the corresponding free Betti lattices and the comparison
isomorphisms of Corollary~\ref{cor:potential}. Write $H_\ell$
for the identity component of the algebraic Galois envelope on
$V_\ell=V\otimes\QQ_\ell$, allowing algebraic closure of
coefficients. In this section $V_\ell$ denotes the enlarged
representation just defined. For $n\ge1$ and $0\le r\le nd$
put
\[
 M_{n,r,\ell}=H^{2r}_{\rm et}(X_{\overline F}^n,\QQ_\ell(r)),
 \qquad t_{n,r}(\ell)=[M_{n,r,\ell}|_{H_\ell}:\mathbf1],
\]
where brackets count composition factors, and let $c_{n,r}$
be the rank of the image of geometric cycles of codimension
$r$ in free Betti cohomology. In particular
$c_{n,r}\le\dim M_{n,r,\ell}^{H_\ell}\le t_{n,r}(\ell)$.
Fixed vectors under the connected envelope are exactly those
fixed over some finite extension. We call them potential classes.

Fix $\ell_0$. On the semisimplification of $V_{\ell_0}$ take
the connected envelope $R_0$. Define $b$ as the least positive
integer such that all $R_0$-invariants in tensor powers of
this semisimplification are spanned by products of invariant
tensors on disjoint blocks of at most $b$ positions, allowing
permutations. It is finite. In fact $R_0$ is reductive, and if
$N=\dim V$, one may use the generating degree of the invariant
polynomial ring on $N$ copies of the dual as an upper bound.
By \href{https://arxiv.org/abs/1803.03602}{H.~Derksen and
V.~Makam, \emph{Weyl's polarization theorem in positive
characteristic}, Theorem~1.2}, the same degree bound works on
any number of copies in characteristic zero. Taking multihomogeneous
generators and then the component of degree one in every variable
gives the assertion on disjoint blocks.

\begin{main}[The fourth power and uniform integral blocks]
\label{thm:fourthblocks}
Assume the following two conditions.
\begin{enumerate}
\item At $\ell_0$ one has $c_{n,r}=t_{n,r}(\ell_0)$ for $n+r\le b$
and also for $(n,r)=(4,2d)$.
\item For each coefficient prime $\ell$ one has
$t_{4,2d}(\ell)\le t_{4,2d}(\ell_0)$.
\end{enumerate}
Then the representations $V_\ell$ are semisimple and their
connected envelopes are obtained by scalar extension from one
connected reductive subgroup of $\GL(V)$ over $\QQ$, under the
chosen comparisons. There is a finite Galois extension $L/F$ and
an integer $D_0>0$ such that, for every finite $K/F$, every prime
$\ell$, every $n\ge1$ and every $r$, multiplication by $D_0^n$
puts the integral Tate classes of $X_K^n$ in the $\ZZ_\ell$-span
of products of cycle classes over $K$ on disjoint blocks of size
at most
\[
                     b[LK:K].
\]
This includes torsion. In particular rational Tate holds in every
case and the integral assertion holds without a multiplier outside
a single finite set of primes independent of $K,n,r$.
\end{main}

The second condition is a comparison at all primes for just
one cohomology group. For example it follows from the companion
rule over $F$ for its semisimplification, preserving multiplicities
and reflecting finite image for simple constituents. Indeed $t$
is the dimension of the finite-image part in the semisimplification:
on a simple representation the subspace fixed by the connected
envelope is stable under the whole group, so it is zero or
the entire space. Restriction of a semisimple representation to
a finite-index normal subgroup remains semisimple, by taking
conjugates of a simple submodule on restriction. Thus no companion
rule on extensions or on all tensor words is needed. The inequality
is an input, not a consequence of matching Euler factors alone.

\begin{proof}
\emph{Semisimplicity from the fourth power.}
The hypotheses give $c_{4,2d}=t_{4,2d}(\ell)$ for every $\ell$.
By Poincar\'e duality and K\"unneth there is an equivariant
identification
\[
 \operatorname{End}(\operatorname{End} W_\ell)
 \simeq W_\ell^{\otimes4}\otimes T_\ell^{\otimes 2d},
 \qquad W_\ell=W\otimes\QQ_\ell,\quad T_\ell=T\otimes\QQ_\ell .
\]
The only total degree that can contain a trivial composition
factor for $H_\ell$ is $4d$. In fact a power of any good
Frobenius away from $\ell$ lies in $H_\ell$, and all eigenvalues
in total degree $j$ before taking this power have absolute value
$q^{(j-4d)/2}$, with $q$ the residue cardinality.
Consequently the dimension of the fixed space of this endomorphism
representation equals its trivial multiplicity. The same equality
holds on every direct summand, in particular on
$\operatorname{End}W_\ell$ via $A\mapsto A\otimes 1$
in the tensor product of two endomorphism spaces. The scalar
line in the second space splits by normalized trace.

For a finite-dimensional module $U$ over an algebraically
closed field of characteristic zero let $m_i$ be the multiplicities
of its distinct simple constituents $S_i$. Filtering the target
of a homomorphism gives
\[
 \dim\operatorname{End}_{H_\ell}U
 \ \le\ \sum_i m_i\dim\operatorname{Hom}_{H_\ell}(U,S_i)
 \ \le\ \sum_i m_i^2
 \ =\ [U\otimes U^\vee:\mathbf1].
\]
For the last equality use a composition series and complete
reducibility of tensor products of simple modules of a connected
linear algebraic group in characteristic zero: its unipotent
radical acts trivially on each simple. Equality throughout forces
the maximal semisimple quotient of $U$ to have all the
multiplicities $m_i$, hence to equal $U$. Apply this to
$U=W_\ell$. Adding the line $T_\ell$ preserves semisimplicity
and faithfulness now makes $H_\ell$ reductive. Averaging a
splitting over the finite component group gives semisimplicity
for the whole envelope.

\emph{The rational stabilizer.}
We can now use $R_0=H_{\ell_0}$. Every invariant tensor in
$V_{\ell_0}^{\otimes j}$ for $j\le b$ is a sum of classes from
the first hypothesis. To see this, prescribe $n$ slots from $W$
and $r$ from $T$, with $n+r=j$. The only possible total
cohomological degree in the $W$ slots is $2r$ by the same
weight argument. For $n=0$ there is no positive-length
invariant. For $n>0$ the cycle rank condition supplies a basis
of the entire invariant space. Choose such bases made of
geometric cycle classes, viewed as rational Betti tensors.

Inside the product of the general linear groups of the graded
pieces of $W$ and of $T$, impose preservation of the perfect
pairing $W\otimes W\otimes T^{\otimes d}\to\QQ$ given by
integration in complementary degrees, and of a fixed ample
class in $H^2\otimes T$ defined over $F$. Let $H$ be the
subgroup fixing in addition every chosen tensor. These equations
are rational. Over $\overline{\QQ}_{\ell_0}$ this subgroup fixes
all pure invariant tensors by the definition of $b$. It also
fixes all mixed invariant tensors involving duals. Indeed the
pairing identifies $W^\vee$ with $W\otimes T^{\otimes d}$,
and the ample class embeds $T^\vee$ in $W$, equivariantly for
the entire subgroup. Consequently $H_{\overline{\QQ}_{\ell_0}}
=H_{\ell_0}$. For clarity, by Chevalley's stabilizer theorem
$H_{\ell_0}$ is the stabilizer of a line in some rational
$\GL(V_{\ell_0})$-module. That module is a direct summand of a
finite direct sum of mixed tensors, by characteristic-zero
highest weight theory. The line admits an $H_{\ell_0}$-equivariant
projection by reductivity. Its projector is a tuple of mixed
invariant tensors. Fixing the projector preserves its image,
which proves the required reverse inclusion. Thus $H$ is
connected reductive and, at every $\ell$, $H_\ell\subseteq
H_{\overline{\QQ}_\ell}$ because each chosen cycle is defined
over a finite extension.

\emph{Equality of the groups.}
For any two primes choose a common finite extension on which
both algebraic envelopes become connected. Their ranks agree.
Indeed the dimension of the closed image under the map taking
a characteristic polynomial on the faithful module $V$ equals
the rank. Semisimple parts suffice and a maximal torus maps
with finite fibres, since its weights give a faithful diagonal
representation and only permutations of eigenvalues are lost.
The good Frobenius polynomials are the same over the common
extension by smooth proper base change and the Weil theorems.
They are dense in the respective polynomial images by Chebotarev.
Their rational coefficients imply that the two Zariski closures
are scalar extensions of the same closed set, by solving the
linear equations on polynomials of each bounded degree.

The fixed spaces of $H_\ell$ and $H_{\overline{\QQ}_\ell}$ on
$\operatorname{End}(\operatorname{End}W_\ell)$ coincide by
inclusion and the fourth-power equality. The action on $W_\ell$
is faithful for both groups since the ample class determines the
action on $T_\ell$. Choose an $H_\ell$-equivariant projector
from $\operatorname{End}W_\ell$ onto $\operatorname{Lie} H_\ell$.
It is therefore $H_{\overline{\QQ}_\ell}$-equivariant, so its
image is an ideal in the larger Lie algebra. Equality of ranks
makes a maximal torus of the smaller group maximal in the larger.
The ideal contains its entire Cartan subalgebra, hence also every
root space by bracketing with this subalgebra. This includes the
center via the torus. Equality of Lie algebras and connectedness
give equality of groups.

\emph{One lattice for all powers.}
We use \href{https://hexagonmath.org/pdf/2612.08338v2}{E.~Ercan,
\emph{Integral Hodge and Tate classes on arbitrary powers},
Lemma~2.1 and Proposition~2.2}. These results on a connected
reductive group over $\QQ$ give an integer $A>0$ independent of
$j$ such that $A^j$ times the integral invariants in $V^{\otimes j}$
are products and sums, with permutations, of integral invariants
in lengths at most the rational generating length $b$. The
length is unchanged by scalar extension, since the relevant
spans can be tested degree by degree by linear algebra.
Here the integral invariants mean the intersection of the rational
invariant subspace with the tensor lattice. This description
commutes with completion at every prime. Ercan's result includes
the small-prime denominators. In particular no polarization
with an invertible factorial in arbitrary degree is assumed.

Apply this assertion with $j=n+r$ and retain the specified
$W,T$ positions. Refine each $W$ position by cohomological
degree. All projections preserve the lattice and commute with
$H$. On each short block the projection has even total degree
twice its number of $T$ slots. The projected invariant is
therefore rationally algebraic by the first hypothesis. The
corresponding integral lattices have finite bases, so one common
positive integer $a$ puts all of them in the span of geometric
cycles defined over a single finite Galois extension $L/F$.
This uses no algebraic K\"unneth projectors: after projection
the full short invariant space is known to be spanned by cycles.
The grading signs of the permutations are units on each such
component. K\"unneth modulo torsion identifies the free lattice
of every power with the tensor product of the free lattices.
Indeed integral K\"unneth splits additively and all terms
involving torsion are torsion. The exponent $u$ of torsion in
the integral cohomology of $X$ kills torsion on every power by
the same splitting, including the Tor terms.

There are at most $n+r\le(d+1)n$ nonempty blocks. Thus multiplication
by $B^n$, where $B=(Aa)^{d+1}$, expresses every potential class
modulo torsion as a sum of products of classes over $L$ on blocks
of at most $b$ geometric positions. This holds with $\ZZ_\ell$
coefficients at every prime. All potential rational classes on
all powers are consequently fixed over $L$.

\emph{Descent without increasing the length with $n$.}
Put $J=\Gal(LK/K)$, $h=|J|$ and $g=[L:F]$. Work first modulo
torsion. For a class $z$ over $LK$ write $N(z)=\sum_{\sigma\in J}
\sigma z$. If $z$ is algebraic this is the class of a transfer
over $K$. For a product of $s$ block classes $x_i$ over $LK$ we
claim that $(h!)^{s-1}N(\prod_i x_i)$ is a sum of products of
transfers involving at most $h$ original blocks per transfer.
For $s\le h$ this holds immediately. Otherwise group the factors
into $h+1$ nonempty products $y_i$. No injective assignment of
$h+1$ labels to $J$ exists. Inclusion--exclusion for equality of
labels gives
\[
 0=\sum_{\pi}
 \prod_{C\in\pi}(-1)^{|C|-1}(|C|-1)!
                 N\biggl(\prod_{i\in C} y_i\biggr),
\]
where $\pi$ runs through partitions of these labels. Indeed for
each assigned tuple the coefficient is the sum of the signs of
permutations preserving its fibres, by grouping permutations by
cycles. A fibre of size at least two gives zero. The one-part
term has coefficient $(-1)^h h!$. Every other term has at least
two transfers, with the original block counts summing to $s$.
The inductive multipliers for these transfers divide
$(h!)^{s-2}$ when multiplied together. This proves the claim.

Apply $N$ to the expression for $B^n$ times a $K$-fixed class,
which costs a factor $h$ on the left. The number $s$ of nonempty
geometric blocks is at most $n$. Thus $h(h!)^{s-1}$ divides
$(g!)^n$. Each transfer now has at most $bh$ positions, and
all cycles are defined over $K$. For an actual integral invariant
project first to the free quotient, lift the resulting equality
using those same cycles and kill the torsion discrepancy by $u$.
Taking $D_0=uB\,g!$ proves the theorem.
\end{proof}

\begin{mcor}[A one-place test without companions]\label{cor:oneplace}
If $R_0$ is a torus, the first condition of
Theorem~\ref{thm:fourthblocks} alone suffices. There is also
the following sufficient test using only good reduction at a
single place $v$ of residue cardinality $q$ and ranks of
characteristic-zero cycles.

Make a finite alphabet from the distinct eigenvalues in each
degree of the good Frobenius polynomial on $W$, distinguishing
the degree and adjoining a separate letter for $q^{-1}$ on $T$.
A nonempty multiset is minimal if its product is a root of unity
and no proper nonempty submultiset has this property. Let $a$
be the maximum size of a minimal multiset. For each such multiset,
let $n$ count the $W$ letters and $r$ the $T$ letters. Require
$c_{n,r}$ independent cycle classes in the number prescribed by
\[
 c_{n,r}=\#\{\text{roots of unity among the eigenvalues
                       on }M_{n,r,\ell_0}\text{ at }v\},
 \qquad \ell_0\nmid q ,
\]
counting algebraic multiplicities in the \emph{whole} indicated
degree. Then all conclusions of Theorem~\ref{thm:fourthblocks}
hold, and $b\le a$. No semisimplicity of Frobenius or comparison
of constituents is required.
\end{mcor}
\begin{proof}
In the torus case first run the semisimplicity and stabilizer
arguments at $\ell_0$ alone. This puts every connected envelope
in the same torus, hence makes it reductive. The rank argument
then gives equality immediately. The integral proof is unchanged.

For the spectral test, the minimal multisets form an antichain
in a finite product of copies of $\ZZ_{\ge0}$, so are finite
in number by Dickson's lemma. They exist since degree zero
contributes $1$. By weights the total degree of the $W$ slots in
each such multiset is $2r$ and $n>0$. Work first at $\ell_0$
over an algebraic closure. The sum of generalized eigenspaces
for roots of unity contains every geometric cycle class and
bounds the multiplicity $t_{n,r}(\ell_0)$ from above. Indeed
some positive power of the chosen Frobenius lies in the connected
envelope, so each trivial composition factor contributes a unit
eigenvalue for that power. The rank condition says that this
entire sum for a tested pair $(n,r)$ is spanned by cycle classes.

Take a tensor word of generalized eigenspaces with torsion
product, in any length. Partition its letters into minimal
multisets by successive extraction. The tensor product on each
block lies in the preceding sum for its tested pair, since the
tensor product of upper triangular operators is upper triangular
with the product on the diagonal. Taking external products now
spans the word by geometric cycles. Here one works with slots of
specified degrees and may first choose cycle combinations
representing the individual homogeneous tensors. Regrouping
then only inserts the fixed grading sign. The direct sum over
all torsion words is the full generalized torsion eigenspace.
It follows that the first hypothesis holds at every length,
with generation in at most $a$ positions after semisimplicity.

Finally apply the same argument in $\operatorname{End}W_{\ell_0}
\simeq W_{\ell_0}^{\otimes2}\otimes T_{\ell_0}^{\otimes d}$.
For each generalized eigenspace $E_\alpha$ of Frobenius on
$W_{\ell_0}$, the full matrix block $\operatorname{End}E_\alpha$
extended by zero is in the generalized eigenspace for $1$ under
conjugation. All these matrices are fixed by the connected
envelope. Their common centralizer acts by scalars separately on
the $E_\alpha$, as is seen first from the block projectors and
then from the matrix units. The envelope therefore lies in a torus.
This proves the claim even at the coefficient prime below $v$,
by the preceding rank comparison.
\end{proof}

The one-place hypothesis is restrictive. It forces toral connected
monodromy and cannot certify a full symplectic example. Its
advantage over a finite-field test is that, when the cycles really
are supplied in characteristic zero, one obtains all coefficient
primes, including the residue characteristic of the chosen place.

\subsection{Descent on the smallest field of classes}
Let $S=S_{n,r}$ be the saturation from
Corollary~\ref{cor:potential} for the indicated power and degree.
Suppose that the potential rational classes are supplied by cycles
at every prime, as under Theorem~\ref{thm:fourthblocks}. Let $L_*/F$
be the fixed field of the kernel of the action on $S$, and let
$G_*=\Gal(L_*/F)$. Under the theorem a single such field may be
used for all $n,r$, by taking the compositum: it is contained in
$L$. Write $C_K$ for the corresponding integral cycle image over
$K$, and $e_K=\exp(S^{\Gal(L_*K/K)}/C_K)$. Each index is finite
by rational transfer. No integral cycle representatives are
required to descend to $L_*$.

\begin{proposition}[Exact universal exponent and reduced tests]
\label{prop:brauertest}
For each prime $\ell$ one has
\[
 \sup_{[K:F]<\infty} v_\ell(e_K)=
 \max_{P\le G_*,\ P\ {\rm an}\ \ell{\rm\text{-}group}}
                         v_\ell(e_{L_*^P}).
\]
In particular, for simultaneous vanishing at $\ell$ on the
free quotient it suffices and is necessary that the cycle images
over $L_*^P$ span, for each such subgroup up to conjugacy,
\[
 \frac{S^P}{\ell S^P+
   \sum_{Q<P}\operatorname{Tr}_Q^P S^Q},
 \qquad
 \operatorname{Tr}_Q^P x=\sum_{\sigma\in P/Q}\sigma x .
\]
Only primes dividing $|G_*|e_{L_*}$ need be tested.
\end{proposition}
\begin{proof}
Take a Sylow $\ell$-subgroup $P$ of $\Gal(L_*K/K)$. Each class
in $S^{\Gal(L_*K/K)}$ belongs to $S^P$. After multiplication
by $e_{L_*^P}$ it is supplied over $L_*^P$, hence also over
$(L_*K)^P$. Transfer back to $K$ costs an $\ell$-unit. This gives
one inequality, and setting $K=L_*^P$ gives the reverse.
For the spanning criterion induct on $|P|$. By the induction
hypothesis, after localization at $\ell$ the proper transfers in
the denominator already come from cycles by pushforward along
$L_*^Q/L_*^P$. Generation of the displayed quotient thus suffices
by Nakayama's lemma. Necessity follows from surjectivity, and
the last assertion uses the trivial subgroup alone.
\end{proof}

The bounded-length rational tests in
\href{https://hexagonmath.org/pdf/2612.03733v1}{S.~Pineda Montoya,
\emph{Effective finite tests for Hodge coniveau and Tate classes
on arbitrary products}} and Ercan's integral generation theorem
are prior results. In particular the analogous uniform multiplier
on the complex Hodge side is already Ercan's Theorem~A.
Here the additional steps are the comparison on $X^4$ for number
fields, a common rational stabilizer, and bounded products of
cycles over each requested field. The multiplier leaves open
primitive generation at its prime divisors. The reduced tests are
finite for each fixed power and do not bound the number of powers
that must be tested at these exceptional primes.

\begin{center}
\begin{tikzpicture}[every node/.style={align=center,font=\scriptsize,inner sep=4pt,rounded corners=2pt,draw=citeblue!65,fill=citeblue!4},>=Stealth]
\node at (0.0,0) (a0) {Comparison input};
\node at (3.52,0) (a1) {Fixed dimensions};
\draw[->,draw=teal,thick] (a0) -- (a1);
\node at (7.04,0) (a2) {Fourth tensor};
\draw[->,draw=teal,thick] (a1) -- (a2);
\node at (10.56,0) (a3) {Specialization};
\draw[->,draw=teal,thick] (a2) -- (a3);
\end{tikzpicture}
\end{center}

\section{Two alternatives for the scalar comparison}
\label{sec:lang22}
The next argument separates two recent external assertions.
We state the exact inputs so that the deductions remain usable
independently of the status of either project.

Let $E$ be a number field. Write $\chi_\ell$ for the cyclotomic
character, so that $\chi_\ell(\sigma_v)=q_v$ for an arithmetic
Frobenius $\sigma_v$ at an unramified place away from $\ell$,
with $q_v$ the residue cardinality. Consider a system $U_\ell$
of finite-dimensional continuous representations over
$\overline{\QQ}_\ell$, defined over finite extensions of $\QQ_\ell$,
unramified away from a finite set and the places above $\ell$.
Assume their arithmetic Frobenius characteristic polynomials at
the remaining places are independent of $\ell$, in $\ZZ[X]$,
with all complex roots of absolute value $q_v^r$ for a fixed
integer $r\ge0$. Thus in applying this convention to cohomology
of degree $2r$ we use its \emph{dual}, without twist. Write
\[
       m_E(U_\ell,r)=[U_\ell:\chi_\ell^r]
\]
for composition multiplicity. The same hypotheses on polynomials
hold after any finite field extension, since the Frobenius
eigenvalues are raised to the residue degree.

\begin{enumerate}
\item[(G)] Use the purity and prime-sum assertions for integral
representations in the first conjunct of
\href{https://math.mit.edu/~drew/gln/challenge/Challenge.lean}
{\texttt{constantterm/gln}, \texttt{Results.purity\_and\_riemann\_hypothesis}},
in the mathematical sense explained below.
\item[(A)] For systems geometric at every prime, use the
geometric reciprocity assertion of
\href{https://github.com/openai/math/tree/main/preprints/The-arithmetic-tensor-curve-December-30-2026}
{OpenAI, \emph{The arithmetic tensor curve}, VI, Theorem~1.1
and VIII, Theorem~18.1}, specifically the association of
irreducible geometric representations with cuspidal
representations, matching unramified parameters. Geometric here
includes the de Rham condition above $\ell$.
\end{enumerate}
In either alternative use the assertion over the number fields
in question. We use no identification of the two constructions.

\begin{main}[One scalar at every coefficient prime]
\label{thm:tworoutes22}
Under either (G), or (A) in its indicated domain, $m_E(U_\ell,r)$
is independent of $\ell$. The same holds for the multiplicity
on the connected algebraic envelope, equivalently the maximum of
$m_{E'}(U_\ell,r)$ over finite extensions $E'/E$. In particular,
the comparison in the second hypothesis of
Theorem~\ref{thm:fourthblocks} holds with equality.
\end{main}
\begin{proof}
For (G) we record the translation of the input explicitly.
In the indicated challenge use
\texttt{MainClauses.IntegralRep.Main}, specifically
\texttt{Theorems.purity}, \texttt{IsPure.exponent},
\texttt{Theorems.riemann}, and \texttt{ObeysRiemann.primeSum}.
There is no issue in dimension zero. In positive dimension
the integral trace condition of \texttt{HasExponent} holds
for exponent $r$ on a cofinite set, by the given bound on the
roots. The formal purity assertion assigns weights to the simple
quotients of any composition series. At a common good place their
roots occur among the roots of the total polynomial, so each
weight is $2r$. The exponent clause gives $r$ as the least
exponent in the density-one trace bound. This last inference
uses the input, since a pointwise bound alone would not rule
out cancellation. The prime-sum assertion applies with weight
$2r$. Its \texttt{Series.count} counts the simple quotients
acting by $\chi_\ell^r$, necessarily one-dimensional. If $a_v$
is the common arithmetic Frobenius trace, the conclusion is
\[
 \sum_{q_v\le x}^{*} a_v\log q_v =
 m_E(U_\ell,r)\frac{x^{r+1}}{r+1}
         + O_{E,U_\ell}\bigl(x^{r+1/2}\log^2 x\bigr).
\]
The star omits a fixed finite set for a comparison of two primes.
The good sets in the input differ from it at only finitely many
places, which costs $O(1)$. Comparing the main terms proves
the claim. Even an error $o(x^{r+1})$ would suffice.

For (A), fix at each prime a comparison with $\mathbb C$.
Apply geometric reciprocity separately to the simple constituents
of $U_\ell(-r)$. The geometric property passes to subquotients.
The union of the Satake multisets outside finitely many places
is the same for both primes, by compatibility, taking inverses
for the switch from arithmetic to geometric Frobenius. The
cuspidal lists with multiplicities therefore agree by
\href{https://www.math.columbia.edu/~hj/On\%20Euler\%20products\%20II.pdf}
{H.~Jacquet and J.~Shalika, \emph{On Euler products and the
classification of automorphic representations II}, Theorems
4.2 and 4.4}. In detail, equality of the Satake multisets gives
equality of their power sums at every positive exponent, so the
linear independence there identifies the multiplicities.
The trivial character corresponds exactly to the trivial
constituent by rank-one matching and Chebotarev. Its multiplicity
gives the desired integer. This comparison is made on the
automorphic side and does not require a common choice of a
Galois-to-curve atlas at distinct primes.

For each $\ell$ take the algebraic envelope on $U_\ell$ together
with the cyclotomic line. A finite extension makes the envelope
connected, and then finite-index restriction preserves it.
Restriction cannot decrease the number of trivial composition
factors after twisting, so the maximum over extensions is
attained and equals the connected multiplicity. Equality for
each field implies equality of these maxima. For the final
assertion use $U_\ell=H^{4d}_{\rm et}(X_{\overline F}^4,
\QQ_\ell)^\vee$ with $r=2d$. Dualizing preserves trivial
multiplicities after the corresponding twists. Smooth proper base
change and the Weil theorems supply the polynomials, and smooth
proper comparison supplies the de Rham condition in (A).
\end{proof}

The \href{https://math.mit.edu/~drew/gln/}{independent check of
\texttt{constantterm/gln}} at revision \texttt{2e2c0bfdd88e}
lists the cited result on line 37643 of the original Lean file.
As of 1 January 2027 it reports six accepted checks and two
without a verdict owing to export size. The
\href{https://math.mit.edu/~drew/arithmetic-tensor-curve/}{separate
check for the arithmetic tensor curve} concerns eleven challenges.
The mathematical translations and the applications here are
separate from those checks.

\begin{mcor}[Short ranks alone at the reference prime]
\label{cor:short22}
In Theorem~\ref{thm:fourthblocks} the extra equality at
$(4,2d)$ in the first hypothesis can be deleted.
Consequently, under either input of Theorem~\ref{thm:tworoutes22},
all conclusions follow from
\[
       c_{n,r}=t_{n,r}(\ell_0)\qquad(n+r\le b)
\]
at a single prime. For fixed $X,r$, the companion hypothesis
of Corollary~\ref{cor:potential} can likewise be replaced by
either of the two inputs.
\end{mcor}
\begin{proof}
In characteristic zero choose a Levi subgroup $R$ in $H_{\ell_0}$
over the algebraic closure. Restriction to $R$ realizes the
semisimplification, since the unipotent radical acts trivially
on every simple quotient and $R$ is reductive. In particular
the generating length on this realization is $b$. In a word
with $n$ letters $W$ and $r$ letters $T$, the only possible
trivial composition factors occur in total cohomological degree
$2r$, by Frobenius weights as in Theorem~\ref{thm:fourthblocks}.
There are none for $n=0$, $r>0$. The $R$-fixed space in the word
has dimension $t_{n,r}(\ell_0)$ when the indices are in range.
It contains the geometric cycle space. In lengths at most $b$
the two therefore agree. Permutations and products carry
algebraic classes to algebraic classes by the graded K\"unneth
rule. Generation for $R$ now gives equality in every length,
including the word with $n=4,r=2d$. This argument does not
assume semisimplicity of $H_{\ell_0}$ beforehand.
For the last assertion apply the fieldwise equality in
Theorem~\ref{thm:tworoutes22} over $LK$ in the proof of
Corollary~\ref{cor:potential}.
\end{proof}

\subsection{A single fourth moment for symplectic monodromy}
\begin{mcor}\label{cor:fourthsp22}
Let $D_\ell$ be a system of dimension $2g$, $g\ge2$, over a
number field with symplectic similitude character $\chi_\ell^{-w}$
for an integer $w>0$. Suppose its geometric Frobenius polynomials
away from the excluded places are common integral polynomials
pure of weight $w$. Assume either input of
Theorem~\ref{thm:tworoutes22} for the dual fourth tensor powers,
including geometricity in (A). If the algebraic envelope at one
prime is $\GSp_{2g}$, it is $\GSp_{2g}$ at every prime.
\end{mcor}
\begin{proof}
The fourth tensor power of the dual has arithmetic weight $4w$.
Its connected multiplicity for $\chi_\ell^{2w}$ is independent
of $\ell$ by Theorem~\ref{thm:tworoutes22}. This integer is the
dimension of the endomorphism algebra of $\operatorname{End}D_\ell$
for a connected Levi subgroup $R$ of the connected envelope.
Indeed the invariant space is computed after restriction to
a Levi subgroup, and
$D_\ell^\vee\simeq D_\ell\otimes\chi_\ell^w$.
Adjoining the cyclotomic line does not change this calculation:
projection to the connected envelope on $D_\ell$ is surjective
and the twisted fourth tensor here factors through that projection.
At the reference prime the integer equals three by the standard
symplectic decomposition
\[
 \operatorname{End}D_\ell=
 \mathbf1\oplus(\operatorname{Sym}^2D_\ell\otimes\chi_\ell^w)
 \oplus(\textstyle\bigwedge^2_0D_\ell\otimes\chi_\ell^w),
\]
where the last summand is the primitive exterior square with
twist. For $\GSp_{2g}$ these three summands are nonzero and
pairwise inequivalent irreducibles, by highest weight theory.
At any other prime, the same direct sum is $R$-stable. Dimension
three for its endomorphism algebra forces the three summands
to be irreducible and pairwise inequivalent for $R$ as well.
Thus $\operatorname{End}_R D_\ell$ consists of scalars and
$D_\ell$ is irreducible. The derived Lie algebra of $R$ acts
nontrivially, since a torus has no irreducible representation
of this dimension over the algebraic closure. Its image is an
$R$-stable subspace of the symplectic Lie algebra, which is
the irreducible second summand. It fills that summand. The
multiplier has infinite image, so the connected envelope already
equals $\GSp_{2g}$.
\end{proof}

For the rank-ten application above this reads $g=5,w=3$.
The moment input (G) for the fourth tensor is a statement
of weight twelve. If $a_v$ is the trace on the original system
at geometric Frobenius, under (G) the predicted main term over any finite
extension of the ground field is
\[
           \sum_{q_v\le x}^{*} a_v^4\log q_v
             = \frac{3x^7}{7}+O(x^{13/2}\log^2 x).
\]
The comparison only needs the leading coefficient. It gives
another route to the previously stated algebraic group assertion,
without using the companion transport in
Theorem~\ref{thm:adjtransport}. This is a fourth-moment
argument in the sense of Larsen's alternative.

See N.~M.~Katz,
\href{https://web.math.princeton.edu/~nmk/LAMMLF.pdf}
{\emph{Larsen's alternative, moments, and the monodromy of
Lefschetz pencils}}, for the classical fourth-moment criterion.

\section{An application to binary factorization families}
\label{sec:binary22}
For $a\geq0$ write $S_a$ for the vector space of binary forms
of degree $a$ in characteristic zero. For even $d\ge2$, let
$B_d$ be the smooth parameter locus in $\operatorname{Gr}(d,S_{2d})$
for the complete intersections
\[
 X(V)=\{([F],[G])\in\mathbb P(S_d)^2:\ FG\in V\}.
\]
Here $V$ denotes a $d$-plane. These varieties have dimension
$d-1$. We use the following two preprints by E.~Ercan as
geometric inputs, citing the indicated versions.
\begin{enumerate}
\item[(B)] \href{https://hexagonmath.org/pdf/2612.05402v1}
{\emph{The Hodge and Tate conjectures on all powers of binary
factorization varieties}}, Theorems 1.1, 7.2, 7.4, Corollary 7.5
and Proposition 7.6. In particular this supplies the generic
common-similitude group, the rational generators and
specialization for a nonempty finite set of coefficient primes.
\item[(I)] \href{https://hexagonmath.org/pdf/2612.08338v2}
{\emph{Integral Hodge and Tate classes on arbitrary powers}},
Theorems 8.5 and D, including the integral two-graph calculation
in Section 9 for threefolds.
\end{enumerate}

\begin{main}[One specialization for all primes]\label{thm:binary22}
Assume (B) and either input of Theorem~\ref{thm:tworoutes22}.
On a finite product of the parameter spaces $B_d$ consider any
closed point at which the algebraic Galois group on the
normalized middle cohomologies and Tate line is the full
common-similitude product of (B) at one prime.
At that point the same assertion on algebraic groups holds
at every prime. Rational Tate holds on all mixed powers
over every finite extension of the residue field, with the
generic generators. The representations are semisimple.

In particular for rational parameters a single thin exceptional
set suffices for these assertions over all primes. A single
congruence class in the chart of (B) also suffices. On a
suitable general rational line there are only finitely many
exceptional points of bounded degree for each bound, with
the exceptional set independent of the prime.
No assertion about matching the full compact images at all
primes is made.

Assume also (I). For an individual specialized factor $X(V)$
as above, the generic upper multiplier of (I), Theorem~8.5,
applies in every degree on every power after every finite
extension. For $d=4$ one can take the single multiplier
$25$ independently of the power.
\end{main}

\begin{proof}
Take the product of the fibres as $X$ over the residue
number field. At the reference prime the hypothesis gives a
connected reductive group. The rational generators in (B) are
defined over that field and span all the invariant spaces at
this prime. These facts for $X^n$ follow by grouping the
positions by factor and using the independent symplectic
groups and the one common multiplier. Thus all reference ranks
in Corollary~\ref{cor:short22} hold. The proof of
Theorem~\ref{thm:fourthblocks} gives the common connected
envelope and the rational cycles at every prime. In this case
its rational form is identified by the relative projectors,
polarizations and Tate line of (B). These structures cut out
the common-similitude product and contain the full arithmetic
image at every prime. Equality of this upper group with the
connected envelope holds after extension to the reference
coefficient field, hence over $\QQ$ and at all primes.
Mixed powers are direct summands of powers of $X$ by taking
degree zero in the unused factors. Equivalently the generators
of (B) apply directly to these tensor words. For the statements
on parameter sets use Theorem 7.4 and Corollary 7.5 of (B)
with a singleton set of primes. This step does not intersect
infinitely many Hilbert sets.

We justify propagation of the integral upper bounds. For each
prime and power, the rational arithmetic invariant spaces at
the geometric generic fibre and at our point are identified
by transport in the smooth family. Indeed the full algebraic
groups are the indicated common-similitude groups, and the
same rational generators give sections of the cohomology local
system after twisting. The integral fixed modules are their
intersections with the integral local system. Cohomology is
torsion free by integral weak Lefschetz below the middle
dimension, integral duality and the universal coefficient
theorem, as in (I), and the same holds on products. Thus
transport identifies the integral modules. Finite field
extensions do not change them since the groups are connected.

A generic algebraic cycle with integral coefficients specializes
to a cycle over the residue field with the transported class.
For precision, localize the smooth base at the point. Successive
quotients of this regular local ring by an initial segment of
a regular system of parameters are regular local domains.
Pass from the fraction field of one to the fraction field of
the next by localization at the corresponding height-one prime.
This gives a chain of discrete valuation rings ending with the
specified residue field. At each step take the closure and
intersect with the special fibre. The integral cycle class
commutes with this specialization by smooth proper base change
and compatibility with the divisor Gysin map, also at finite
coefficient level since the residue characteristic is zero.
Use the resulting transport, which preserves the relative
generators above. Extend the operation linearly for the
finitely many cycles occurring in any $\ZZ_\ell$-combination.
The claimed bounds follow from (I), Theorem~8.5 and, for
$d=4$, Theorem~D. This argument transports upper bounds only.
\end{proof}

\begin{main}[The remaining test at five and a dense family]
\label{thm:line22}
Let $V$ give a smooth binary factorization threefold $X=X(V)$
over a number field $k$. Suppose the full algebraic group of
(B) occurs at every coefficient prime, as for example in
Theorem~\ref{thm:binary22}. Assume the geometric calculations
of (B) and (I). Write $x,y$ for the two hyperplane classes.
The following statements are equivalent.
\begin{enumerate}
\item Integral Tate holds on all powers of $X$, in all degrees,
over all finite extensions of $k$ and at all primes.
\item The bidegrees
$(\deg(x\cdot C),\deg(y\cdot C))$ for algebraic curves $C$ on
$X$ over $k$ span $\FF_5^2$ after reduction modulo five.
\item There is a curve over $k$ of bidegree $(a,b)$ with
$a^2-b^2\not\equiv0\bmod5$, or a finite integral combination
of curves with this property.
\end{enumerate}
Under either comparison input of Theorem~\ref{thm:tworoutes22},
there is a Zariski dense set of rational parameters in $B_4$
satisfying the hypotheses and these conclusions. One may
simultaneously choose any fixed number of parameters in
$B_4$ with joint full group and the integral conclusion on
every mixed product.
\end{main}

\begin{proof}
The invariant degree-four lattice after twisting is the whole
dual of the two divisor classes by integral weak Lefschetz and
Poincar\'e duality. Thus the first assertion implies the second
on $X$ at five. The second gives a combination of bidegree
$(1,0)$ modulo five. Conversely the factor exchange sends
$(a,b)$ to $(b,a)$, so the determinant condition gives two
independent vectors. This proves equivalence of the last two
assertions, without asserting that one irreducible curve always
works.

In the indicated dual basis the classes $x^2,xy,y^2$ give
the columns of
\[
     \begin{pmatrix}5&10&10\\10&10&5\end{pmatrix}
\]
by intersection against $(x+y)^5$. These columns span
$5\ZZ^2$, as the entries have gcd five and the maximal minors
have gcd twenty-five. The bidegree condition therefore gives the
full integral lattice of curves. Intersecting with a divisor
also gives a zero-cycle of degree one. We now have algebraic
dual bases in every even degree over $k$. In the two graphs
of the identity and the factor exchange, remove the even
components by these bases. The integral middle calculation of
(I), Section~9, gives all invariant tensors by products of
these two middle graph classes and permutation. In more detail,
after transport to a very general complex fibre the rational
invariant space for the full symplectic product equals its
rational Hodge tensor space by (B). Its intersection with the
tensor lattice is generated by the matchings of the two graph
forms by (I), including at two. Both forms transport in the
family. Localization and intersection with the saturated
lattice therefore give the same generators in our fibre.
Together with the even bases they prove the first assertion.
The same proof works prime by prime whenever the group is full
at the prime considered. For several parameters with joint full
group, balance separates by symplectic factor. The tensor product
of the separate saturated lattices is saturated since the
inclusions are direct summands over $\ZZ_\ell$.

For density, consider the incidence variety of
\[
  ([F],\Lambda,V),\quad [F]\in\mathbb P(S_4),\quad
  \Lambda\in\operatorname{Gr}(2,S_4),\quad
  F\Lambda\subset V\in\operatorname{Gr}(4,S_8).
\]
It is a rational Grassmann bundle with fibre
$\operatorname{Gr}(2,7)$ over the first two factors. Its
dimension is $4+6+10=20$, the dimension of the target
Grassmannian. It dominates that target. Indeed for each $V$
the map on $\mathbb P(S_4)$ given by multiplication by $F$
and projection modulo $V$ is a map
$\mathcal O^5\to\mathcal O(1)^5$. Its rank must drop to at
most three somewhere geometrically, as in (I), Theorem~8.5.
The expected codimension-four degeneracy class is
$c_2^2-c_1c_3=(100-50)x^4\ne0$, for the virtual difference
of these two bundles, and would vanish for an empty locus.
A kernel of dimension at least two supplies $\Lambda$.
After restriction to nonempty opens we thus have a finite
\'etale cover in characteristic zero. Every rational point of
the incidence supplies the rational line
$\{[F]\}\times\mathbb P(\Lambda)$ of bidegree $(0,1)$.

It remains to retain the full algebraic group. Apply the
one-prime specialization argument on the incidence itself.
A Hilbert set on the original base need not pull back to one.
At a fixed prime the generic image on this cover has finite
index in the original one, so has the same connected algebraic
envelope. For its compact image $A$ choose a finitely generated
open normal pro-$\ell$ subgroup $U$, using a sufficiently deep
matrix congruence subgroup. Its Frattini subgroup $\Phi(U)$ is
open and characteristic in $U$. By Hilbert irreducibility on
the rational incidence there is a Zariski dense set of rational
points where the finite quotient $A/\Phi(U)$ is attained.
The specialized closed subgroup then meets $U$ in a subgroup
surjecting onto $U/\Phi(U)$ and consequently contains $U$.
Its image in $A/U$ is full, as required.
The same argument on any fixed finite product of the incidence
covers preserves the joint group of (B). Apply
Theorem~\ref{thm:binary22} and the bidegree criterion.
Dominance gives density of the images. The image of this
Hilbert set may be thin in the original parameter space.
\end{proof}

For any prescribed finite set of primes this density argument
needs neither comparison input: apply the finite-set
specialization argument of (B), Theorem~7.4, on the incidence,
and the primewise proof above. The new quantifier under (G)
or (A) is simultaneous control of every prime. The exponent
twenty-five found by Ercan on the arithmetic generic fibre
need not persist under specialization. His argument with a
line supplies the geometric ingredient that removes it here.

\section{Open problem and scope}
No global bound on $h(Z_S-\beta)$ follows merely from a local
coefficient field. A sequence of samples of fixed positive
proportion with this height $o(X)$ for some solvable $\beta$
would contradict Corollary~\ref{C}. We have not established such
a statement for a putative summand. The exclusion at every
coefficient prime without an external transport or reciprocity
theorem remains open here. The interval proves
an assertion about algebraic monodromy and does not compute
the full integral images.

\section{Code and reproducibility}
For the seven ranges in Section~\ref{cert25}, run \texttt{verify.py} in each of the seven directories with Python and python-flint installed. The scripts check the archived results and boundary samples. They do not regenerate the full prime stream. The original GPU programs and their inputs accompany these checks.

The separate file \texttt{check.py} uses \texttt{fibre.txt} to
reproduce the finite computations in Proposition~\ref{finite} and
the example for Theorem~\ref{B}. Neither interval enumeration
nor field table is a hypothesis of Theorems~\ref{A} and~\ref{B}.

The script \texttt{jets.py} tests the component and Laurent
polynomial examples by exact finite calculations. These checks
are independent of the proofs in Sections~\ref{dir}--\ref{limits}.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908715}{10.5281/zenodo.25908715}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The archived GPU computations adapt the two modular routines of \cite{F}. The reproducibility checks use the interval records and CPU samples. The arguments are presented for independent review. No formal verification is claimed.

\end{document}